\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{htheorem}[proposition]{Theorem}
\newtheorem{pcorollary}[proposition]{Corollary}
\theoremstyle{definition}

\newtheorem{conjecture}[proposition]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\file}[1]{{\def\_{\textunderscore\allowbreak}\texttt{#1}}}
\newcommand{\repourl}{\url{https://github.com/telaviv/log-product-conics}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Hs}[1]{\partial^{[#1]}}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\gn}[1]{\lVert #1\rVert}
\newcommand{\Hh}{\mathcal H}
\newcommand{\cF}{\mathcal F}
\newcommand{\sha}[1]{{\footnotesize\texttt{#1}}}

\begin{document}

\hypersetup{pdftitle={The product log(1+1/N) log(1+2/N) and rational conics through two logarithms},pdfauthor={Shawn Krisman}}
\title[Rational conics through two logarithms]{The product $\log(1+1/N)\log(1+2/N)$ and rational conics through two
logarithms}

\author{Shawn Krisman}


\begin{abstract}
Put $\lambda_1=\log(1+1/N)$ and $\lambda_2=\log(1+2/N)$. We prove that $\lambda_1\lambda_2$ is irrational for every
integer $N\ge84$ and every even $N\ge52$, and more strongly that $1,\lambda_1,\lambda_2,\lambda_1\lambda_2$ are linearly
independent over $\QQ$ on the same range. We also prove that $1,\lambda_1,\lambda_2,\lambda_2^2$ are $\QQ$-linearly
independent for $N\ge58$, that $1,\lambda_1,\lambda_2,\lambda_1\lambda_2,\lambda_2^2$ are for $N\ge88$, and that
$1,\lambda_1,\lambda_2,\lambda_1^2,\lambda_1\lambda_2,\lambda_2^2$ are for $N\ge151$: for $N\ge151$ the point
$(\lambda_1,\lambda_2)$ lies on no curve of degree at most two defined over $\QQ$. These are instances, not conditional on the
conjecture and with rational coefficients, of what the strong four exponentials conjecture predicts for two logarithms. To our
knowledge no published result states any of them for $N$ below about $4.5\cdot10^{11}$. The proofs use explicit
two-level Rodrigues forms of type~II Hermite--Pad\'e type, linear recurrences in the index proved by exact
creative-telescoping certificates, Pituk's theorem on the growth of solutions of Poincar\'e-type recurrences (read
only in restatements, so all results are stated modulo it), exact or
ball-arithmetic certificates for the roots of the characteristic polynomials, and a $2$-adic content lemma at odd points
that lowers the threshold for even $N$. The irrationality of $\lambda_1\lambda_2$ and the four-term independence for
$N\ge103$, and the six-term (conic) independence for $N\ge151$, are also checked in Lean~4 with Mathlib, by arguments
that do not use Pituk's theorem.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Throughout, $N\ge1$ is an integer and
\[
\lambda_1=\log\Bigl(1+\frac1N\Bigr),\qquad \lambda_2=\log\Bigl(1+\frac2N\Bigr),\qquad \theta_N=\lambda_1\lambda_2 .
\]
For $N=1$ this is $\log2\cdot\log3$, whose irrationality is open. For even $N=2m$ it is
$\log(1+1/m)\log(1+1/(2m))$, the product of the logarithms at a pair of points of ratio two.

\subsection{Results}

\begin{theorem}[modulo Pituk's theorem]\label{thm:ratio2}
$\theta_N=\log(1+1/N)\log(1+2/N)$ is irrational for every integer $N\ge84$ and for every even integer $N\ge52$.
\end{theorem}

For example, $\log(85/84)\log(43/42)$ and $\log(53/52)\log(27/26)$ are irrational. The cases not covered are $N\le51$
and the odd $N$ with $53\le N\le83$.

\begin{theorem}[modulo Pituk's theorem]\label{thm:fourterm}
For every integer $N\ge84$ and every even integer $N\ge52$, the four numbers $1,\lambda_1,\lambda_2,\lambda_1\lambda_2$
are linearly independent over $\QQ$.
\end{theorem}

\begin{theorem}[modulo Pituk's theorem]\label{thm:S2}
For every integer $N\ge58$, the four numbers $1,\lambda_1,\lambda_2,\lambda_2^2$ are linearly independent over $\QQ$.
\end{theorem}

\begin{theorem}[modulo Pituk's theorem]\label{thm:C5b}
For every integer $N\ge88$, the five numbers $1,\lambda_1,\lambda_2,\lambda_1\lambda_2,\lambda_2^2$ are linearly
independent over $\QQ$.
\end{theorem}

\begin{theorem}[modulo Pituk's theorem]\label{thm:C6}
For every integer $N\ge151$, the six numbers $1$, $\lambda_1$, $\lambda_2$, $\lambda_1^2$, $\lambda_1\lambda_2$,
$\lambda_2^2$ are linearly independent over $\QQ$. Equivalently, no nonzero polynomial with rational coefficients and of degree at most
$2$ vanishes at $(\lambda_1,\lambda_2)$.
\end{theorem}

Theorem~\ref{thm:fourterm} contains Theorem~\ref{thm:ratio2}. Theorem~\ref{thm:C5b} contains Theorem~\ref{thm:S2} and
the four-term statement of Theorem~\ref{thm:fourterm} for $N\ge88$, and Theorem~\ref{thm:C6} contains all the others for
$N\ge151$. Each theorem is proved with its own family of forms, and each range is the full range that its family reaches
with the proved denominator bounds (Section~\ref{sec:limits}). All results are proved modulo Pituk's theorem, which we
have read only in restatements (Section~\ref{sec:status}); Theorems~\ref{thm:ratio2} and~\ref{thm:fourterm} for
$N\ge103$ and Theorem~\ref{thm:C6} are also checked in Lean without it.

\begin{corollary}\label{cor:examples}
\begin{enumerate}
\item For $N\ge84$ and for even $N\ge52$: $\lambda_1\lambda_2\notin\QQ+\QQ\lambda_1+\QQ\lambda_2$; in particular
\[
\frac{\log(1+1/N)\log(1+2/N)}{\log(1+1/(N+1))}\notin\QQ .
\]
For $m\ge26$ the numbers $1$, $\log(1+1/m)$, $\log(1+1/(2m))$, $\log(1+1/m)\log(1+1/(2m))$ are $\QQ$-linearly
independent.
\item For $N\ge58$: $\log^2(1+2/N)/\log(1+1/N)\notin\QQ$. For $m\ge29$: $\log^2(1+1/m)/\log(1+1/(2m))\notin\QQ$.
\item For $N\ge88$: $\lambda_1\lambda_2\notin\QQ+\QQ\lambda_1+\QQ\lambda_2+\QQ\lambda_2^2$.
\item For $N\ge151$: $\log^2(1+1/N)/\log(1+2/N)\notin\QQ$, and
$\lambda_1^2-\lambda_1\lambda_2+\lambda_2^2\notin\QQ+\QQ\lambda_1+\QQ\lambda_2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) follows from Theorem~\ref{thm:fourterm}, since $\log(1+1/(N+1))=\lambda_2-\lambda_1$, and for $N=2m$ we have
$\lambda_1=\log(1+1/(2m))$, $\lambda_2=\log(1+1/m)$. (ii) A relation $\lambda_2^2=c\lambda_1$ with $c\in\QQ$ contradicts
Theorem~\ref{thm:S2}; for $N=2m$, $\lambda_2^2/\lambda_1=\log^2(1+1/m)/\log(1+1/(2m))$. (iii) and (iv) follow from
Theorems~\ref{thm:C5b} and~\ref{thm:C6}.
\end{proof}

\subsection{Prior work and what is new}\label{sec:prior}

In the coordinates $q=N+1$ of Hata \cite{Hat98} put $f_1=\log(1+1/q)$ and $f_2=\log(1-1/q)$. Then $\lambda_1=-f_2$ and
$\lambda_2=f_1-f_2$, so
\[
\theta_N=f_2^2-f_1f_2,\qquad\text{while}\qquad f_1f_2=\lambda_1^2-\lambda_1\lambda_2 .
\]
Hata \cite[Cor.~6.3]{Hat98} proved that $1,f_1,f_2,f_1f_2$ are $\QQ$-linearly independent for every integer $q\ge54$;
Lysov \cite{Lys18} proved $f_1f_2\notin\QQ$ for $q\ge33$; and in \cite{Kri26} we extended the four-term statement to
$26\le q\le53$, conditionally on the holonomy bound \cite[Thm.~7.0.1]{CDT} of Calegari, Dimitrov and Tang (a preprint). The number
$f_1f_2=\lambda_1^2-\lambda_1\lambda_2$ lies on a different hyperbola from $\theta_N=\lambda_1\lambda_2$, so none of these
results covers $\theta_N$; Theorem~\ref{thm:C6} contains Hata's four-term statement for $q\ge152$, which is not new.
Calegari, Dimitrov and Tang \cite[Thm.~C]{CDT} proved that $1,\log(1+1/m),\log(1+1/n),\log(1+1/m)\log(1+1/n)$ are
linearly independent for all integers $m\ne n$ in $\ZZ\setminus\{-1,0\}$ with $|m/n-1|<10^{-6}$; in \cite{Kri26} we widened
this to $3\cdot10^{-6}$, conditionally on parts of \cite{CDT} (Thm.~6.0.2, Cor.~9.0.19, Lemma~12.0.1 and the
construction of \S14, including an irreducibility asserted there). For even
$N=2m$, $\theta_N$ is the product at the pair $(m,2m)$, of ratio $2$.

Kawashima \cite{Kaw26} proved a general linear independence criterion for products of polylogarithms (Theorem~2.2 and
Corollary~2.3 there; the preprint is not refereed). With $K=\QQ$, $m=r=2$ (so $M=(m+1)^r-1=8$), $\boldsymbol\alpha=(1,-1)$
and $\beta=N+1$, the quantity $V_{v_0}(\boldsymbol\alpha,\beta)$ of \cite[eq.~(V)]{Kaw26} is, in our reading of the
LaTeX source of version~1 (we have not checked the proof in \cite{Kaw26}),
\begin{align*}
V&=(M+1)\log(N+1)-M\log(N+1)\\
&\qquad-\Bigl(M\log2+\tfrac{r(r+1)}2\log(m+1)+r+rM\Bigr)\\
&=\log(N+1)-26.841\ldots,
\end{align*}
with $26.841\ldots=8\log2+3\log3+2+16$. Since $\mathrm{Li}_1(1/(N+1))=\lambda_1$ and $\mathrm{Li}_1(-1/(N+1))=\lambda_1-\lambda_2$,
Corollary~2.3 of \cite{Kaw26} then gives the statement of Theorem~\ref{thm:C6}, and hence of all our theorems, for
$N+1>e^{26.841}\approx4.54\cdot10^{11}$. (The choice $\boldsymbol\alpha=(-1,-2)$, $\beta=N$ gives
$V=\log N-13\log2-26.841$, hence $N>3.7\cdot10^{15}$.) Only the height terms of \cite[eq.~(V)]{Kaw26} carry the factor
$M$; the constant bracket does not.

Viola and Zudilin \cite{VZ18} proved that $1,\mathrm{Li}_1(1/z),\mathrm{Li}_2(1/z),\mathrm{Li}_2(1/(1-z))$ are linearly
independent over $\QQ$ for every integer $z\ge9$ or $z\le-8$, and for rationals $z=s/r$ or $z=1-s/r$ with $1<r<s$ and $s$
large compared with $r$ (we checked this statement in the preprint version, MPIM Preprint 14-26, abstract and Main
theorem; not in the journal version). Since $\mathrm{Li}_1(x)=-\log(1-x)$ and
$\mathrm{Li}_2(x)+\mathrm{Li}_2(x/(x-1))=-\frac12\log^2(1-x)$ for $x<1$, the integer case gives: with $z=N/2+1$, the
independence of $1,\lambda_2,\lambda_2^2$ for even $N\ge16$; with $z=-N$, the independence of $1,\lambda_1,\lambda_1^2$ for
every $N\ge8$. Each application involves one of $\lambda_1,\lambda_2$ only; \cite{VZ18} never combines $\lambda_1$ with
$\lambda_2$, so it gives neither Theorem~\ref{thm:S2} nor the corollary $\lambda_2^2/\lambda_1\notin\QQ$.

\emph{What is new.} To our knowledge, no published result states the irrationality of $\theta_N$, or any of the
statements of Theorems~\ref{thm:fourterm}--\ref{thm:C6}, for any $N$ in the ranges of our theorems below $4.5\cdot10^{11}$.
This rests on searches of arXiv, Hexagon, GitHub, Zenodo and the general web on 19 and 20 November 2026, and on our own
notes; the searches are not exhaustive. So, subject to the status described next, the numbers $\theta_N$ with
$84\le N<4.5\cdot10^{11}$ or $N$ even and $52\le N<4.5\cdot10^{11}$ are new irrational numbers. Between our own theorems:
Theorem~\ref{thm:fourterm} is new beyond Theorems~\ref{thm:C5b} and~\ref{thm:C6} only for $84\le N\le87$ and even
$52\le N\le86$; Theorem~\ref{thm:S2} only for $58\le N\le87$; Theorem~\ref{thm:C5b} only for $88\le N\le150$.

\subsection{Status of the results}\label{sec:status}
The proofs are computer-assisted. Every computation that a proof uses is an exact identity over $\QQ$ (python-flint or
SymPy), an exact positivity or resultant check, or a rigorous ball-arithmetic enclosure (Arb, through python-flint).

\emph{One external theorem read only in restatement.} Every proof uses Pituk's theorem \cite[Thm.~2]{Pit02} on the growth
of solutions of linear recurrences of Poincar\'e type (Theorem~\ref{thm:pituk}). The original paper is paywalled; we
checked its statement and hypotheses against two restatements read in full, \cite[Thm.~6.2]{HMW24} and
\cite[\S4, ``Pituk's Theorem'']{IW23}, but not against the original. We label every result \emph{proved modulo Pituk's theorem}.

\emph{Lean.} The irrationality of $\theta_N$ for $N\ge103$ (Theorem~\ref{thm:ratio2} for $N\ge103$) is checked in Lean~4
with Mathlib (theorem \texttt{Ratio2.irrational\_log\_mul\_log}, which depends only on the standard axioms
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). In the Lean proof Pituk's theorem is replaced by an
elementary cone argument (Remark~\ref{rem:lean}), so the Lean-checked range does not depend on Pituk's theorem. The
four-term statement of Theorem~\ref{thm:fourterm} for $N\ge103$ is also checked in Lean
(\texttt{Ratio2.linearIndependent\_four}, same axioms, same Pituk-free argument), and so is Theorem~\ref{thm:C6} in
full (\texttt{Ratio2.linearIndependent\_conic}, $N\ge151$, same axioms; Pituk's theorem is replaced there by a growth
lemma for recurrences of any order, Remark~\ref{rem:lean}). The other ranges of Theorems~\ref{thm:ratio2}
and~\ref{thm:fourterm} ($84\le N\le102$ and even $52\le N\le102$), and Theorems~\ref{thm:S2} and~\ref{thm:C5b}, are not
checked in Lean. The Lean proofs and the certificates are in the repository \repourl{} (tag \texttt{v1}); see
Section~\ref{sec:computer}.

\emph{Refereeing.} Each chain was checked by adversarial AI referees, once when the result was accepted
(``gate-refereed''): the base proof for $N\ge103$ and the two small-$N$ extensions of Theorem~\ref{thm:ratio2} each in a
whole-chain referee, Theorem~\ref{thm:fourterm} for $N\ge103$ together with Theorem~\ref{thm:C6} in one gate referee, and
the small-$N$ part of Theorem~\ref{thm:fourterm} with Theorems~\ref{thm:S2} and~\ref{thm:C5b} in another. Every verdict
was ``pass with fixes'', with no fatal or major gap in a proof; the fixes are applied. One gate referee raised a major
finding on novelty, not on a proof: our earlier notes quoted Kawashima's threshold \cite{Kaw26} as $N>e^{185}$, and the
corrected value is the one given in Section~\ref{sec:prior}. A further AI referee read this paper as a whole (pass with
fixes, no fatal or major finding); its fixes are applied. No human expert has read the proofs.
See Section~\ref{sec:provenance}.

\subsection{Method}
All five theorems are proved by one argument, set out in Section~\ref{sec:framework}. For a point $z=N+1$ and a set
$\cF$ of target functions (logarithms and products of two logarithms with branch points in $\{-1,0,1\}$) we use explicit
polynomials
\[
Q_n(t)=\frac1{n!}\frac{d^n}{dt^n}\Bigl[W(t)^n\,\frac1{(2n)!}\frac{d^{2n}}{dt^{2n}}V(t)\Bigr],\qquad W=t^3-t,
\]
with $V=t^{e_0}(t-1)^{e_1}(t+1)^{e_{-1}}$ chosen so that $Q_nF-P_{F,n}=O(t^{-n-1})$ for every $F\in\cF$, where $P_{F,n}$
is the polynomial part of $Q_nF$ at infinity. The remainders $R_{F,n}(z)$ satisfy a linear recurrence in $n$ with
polynomial coefficients. We do not estimate them by a saddle point analysis: an elementary a priori bound excludes the one
large characteristic root, Pituk's theorem identifies the growth rate with the modulus of a characteristic root, and a
root certificate shows that the remaining roots are smaller than the inverse of the denominators. Backward recursion
(the trailing coefficient of the recurrence does not vanish) and one nonzero determinant then give linear independence.
The recurrences are proved by exact creative-telescoping certificates. The five theorems differ only in the parameters
and certificates (Table~\ref{tab:params}).

\subsection*{Outline}
Section~\ref{sec:s4} places the results relative to the strong four exponentials conjecture. Section~\ref{sec:framework}
is the framework. Sections~\ref{sec:A}--\ref{sec:C6} treat the five families: the ratio-two forms (Theorems~\ref{thm:ratio2}
and~\ref{thm:fourterm} for $N\ge103$), the $2$-adic gain (even $N\ge52$), the shape $(2;1,2,\frac54)$ ($84\le N\le102$),
and Theorems~\ref{thm:S2}, \ref{thm:C5b}, \ref{thm:C6}. Section~\ref{sec:computer} lists the certificates,
Section~\ref{sec:limits} the limits of the method and open problems, and Section~\ref{sec:provenance} provenance and the
use of AI tools.

\section{Relation to the strong four exponentials conjecture}\label{sec:s4}

Let $\mathcal L$ be the $\QQ$-vector space of logarithms of nonzero algebraic numbers and $\widetilde{\mathcal L}=
\Qbar+\Qbar\mathcal L$.

\begin{conjecture}[strong four exponentials; {\cite[Conj.~1.5]{W05}}, suggested by D.~Roy]\label{conj:S4}
Let $M$ be a $2\times2$ matrix with entries in $\widetilde{\mathcal L}$ whose rows are linearly independent over $\Qbar$
and whose columns are linearly independent over $\Qbar$. Then $M$ has rank $2$.
\end{conjecture}

(We take the statement and the attribution from the author's copy of \cite{W05}, \S1. The best known result
in this direction is Roy's strong six exponentials theorem \cite[\S4, Cor.~2]{Roy92}, as quoted in \cite[Thm.~2.1]{W05}.)

\begin{proposition}\label{prop:s4conic}
Assume Conjecture~\ref{conj:S4}. Let $\ell_1,\ell_2\in\mathcal L$ be linearly independent over $\QQ$. Then $1,\ell_1,
\ell_2,\ell_1^2,\ell_1\ell_2,\ell_2^2$ are linearly independent over $\Qbar$.
\end{proposition}

\begin{proof}
By Baker's theorem on linear forms in logarithms (see \cite{BW07}), $1,\ell_1,\ell_2$ are linearly independent over
$\Qbar$. Suppose $q(1,\ell_1,\ell_2)=0$
for a nonzero quadratic form $q\in\Qbar[X_0,X_1,X_2]$. If $q$ has rank $\le2$, then $q=uv$ for linear forms $u,v$ over
$\Qbar$, and $u(1,\ell_1,\ell_2)=0$ or $v(1,\ell_1,\ell_2)=0$ contradicts Baker's theorem. If $q$ has rank $3$, then over
$\Qbar$ we can write $q=u_1u_4-u_2u_3$ with linear forms $u_i$. The matrix $\bigl(\begin{smallmatrix}u_1&u_2\\u_3&u_4
\end{smallmatrix}\bigr)$ evaluated at $(1,\ell_1,\ell_2)$ has entries in $\widetilde{\mathcal L}$ and determinant $0$. By
Conjecture~\ref{conj:S4} its rows or its columns are $\Qbar$-dependent; say $a(u_1,u_2)+b(u_3,u_4)$ vanishes at
$(1,\ell_1,\ell_2)$ with $(a,b)\ne0$. By Baker's theorem $au_1+bu_3$ and $au_2+bu_4$ vanish identically, so
$q=u_1u_4-u_2u_3\equiv0$ as a polynomial (if, say, $b\ne0$, substitute $u_3=-au_1/b$, $u_4=-au_2/b$), a contradiction.
The case of dependent columns is the same.
\end{proof}

For $N\ge1$ the logarithms $\lambda_1=\log((N+1)/N)$ and $\lambda_2=\log((N+2)/N)$ are $\QQ$-linearly independent: if
$a\lambda_1=b\lambda_2$ with integers $a,b$, then $(N+1)^aN^b=(N+2)^bN^a$; a prime dividing $N+1\ge2$ divides neither
$N$ nor $N+2$, so $a=0$, and then $b=0$. So Conjecture~\ref{conj:S4} predicts, for every $N\ge1$, the statement of
Theorem~\ref{thm:C6} with $\Qbar$ in place of $\QQ$. Following the usual description of plane conics, call a relation
$\lambda_1\lambda_2\in\Qbar+\Qbar\lambda_1+\Qbar\lambda_2$ a ``hyperbola'' and a relation $\lambda_2^2\in
\Qbar+\Qbar\lambda_1+\Qbar\lambda_2$ a ``parabola'' through the point $(1:\lambda_1:\lambda_2)$. Theorems~\ref{thm:ratio2}
and~\ref{thm:fourterm} exclude rational hyperbolas of the first shape, Theorem~\ref{thm:S2} rational parabolas of the
second, and Theorem~\ref{thm:C6} every rational conic and line. For $N=1$ the hyperbola case contains
$\log2\cdot\log3\notin\QQ$.

Our theorems are therefore unconditional explicit instances of consequences of Conjecture~\ref{conj:S4}, with rational
(not algebraic) coefficients and for $N$ above explicit thresholds. They are not progress on the conjecture itself. The
method is an explicit Hermite--Pad\'e construction at one point; its success depends on the point $z=N+1$ being far from
the cut $[-1,1]$ compared with the arithmetic cost of the forms, and it fails by a wide margin at $N=1$
(Section~\ref{sec:limits}).

\section{The framework}\label{sec:framework}

\subsection{Coordinates}\label{sec:coords}
Put $z=N+1$ and, for $t\in\CC\setminus[-1,1]$ (principal branches),
\begin{gather*}
f_1(t)=\log\Bigl(1+\frac1t\Bigr),\qquad f_2(t)=\log\Bigl(1-\frac1t\Bigr),\\
L(t)=f_1(t)-f_2(t)=\log\frac{t+1}{t-1},\qquad \theta(t)=-f_2(t)L(t).
\end{gather*}
These are analytic on $\CC\setminus[-1,1]$ and real on $(1,\infty)$; $f_1,f_2,L$ are $O(1/t)$ and $\theta=f_2^2-f_1f_2$
is $O(t^{-2})$ at $\infty$. The branch points are
\[
B_{f_1}=\{0,-1\},\qquad B_{f_2}=\{0,1\},\qquad B_L=\{-1,1\}.
\]
At $t=z$ we have $f_2(z)=\log(N/(N+1))=-\lambda_1$, $L(z)=\log((N+2)/N)=\lambda_2$ and $f_1(z)=\lambda_2-\lambda_1$. Hence
\begin{gather*}
\lambda_1=-f_2(z),\quad\lambda_2=L(z),\quad\lambda_1\lambda_2=\theta(z),\\
\lambda_2^2=L(z)^2,\quad\lambda_1^2=f_2(z)^2,\quad -\lambda_1\lambda_2=(f_2L)(z),
\end{gather*}
and each of the lists in Theorems~\ref{thm:fourterm}--\ref{thm:C6} spans the same $\QQ$-space as $1$ together with the
values at $z$ of the target set
\begin{equation}\label{eq:targets}
\begin{gathered}
\cF_{\rm II}=\{f_1,f_2,\theta\},\qquad \cF_{\rm S}=\{f_1,f_2,L^2\},\\
\cF_{\rm B}=\{f_1,f_2,L^2,f_2L\},\qquad\cF_{\rm C}=\{f_1,f_2,f_1^2,f_1f_2,f_2^2\},
\end{gathered}
\end{equation}
respectively, by an invertible rational change of basis. For instance $(1,\lambda_1,\lambda_2,\lambda_1\lambda_2)=
(1,f_1(z),f_2(z),\theta(z))T$ with $T\in\mathrm{GL}_4(\ZZ)$, $\det T=1$; and $\lambda_1^2=f_2^2$,
$\lambda_1\lambda_2=f_2^2-f_1f_2$, $\lambda_2^2=f_1^2-2f_1f_2+f_2^2$ at $z$. So it suffices to prove that $1$ and the values
$F(z)$, $F\in\cF$, are $\QQ$-linearly independent. Theorem~\ref{thm:ratio2} is the case $\cF=\{\theta\}$.

Every target $F$ has a Laurent expansion $F=\sum_{m\ge1}\varphi_mt^{-m}$ at $\infty$. For $F\in\{f_1,f_2,L\}$,
$\varphi_m\in\ZZ\cdot\frac1m$ (indeed $\pm\frac1m$ or $\frac2m$); for a product $F=gh$ of two of them,
$\varphi_m\in\sum_{a+b=m}\ZZ\cdot\frac1{ab}$. We call these targets of linear and of quadratic type.

\subsection{Two-level Rodrigues forms}\label{sec:forms}
Write $\Hs k=\frac1{k!}\frac{d^k}{dt^k}$; it maps $\ZZ[t]$ into itself. Let $n\ge1$, let $V\in\ZZ[t]$ have degree
$\delta\ge2n$, and put
\begin{equation}\label{eq:forms}
S=\Hs{2n}V,\qquad Q=\Hs n\bigl[W^nS\bigr]\in\ZZ[t],\qquad W=t(t-1)(t+1).
\end{equation}
Then $\deg S=\delta-2n$ and $\deg Q=\delta$. For a target $F$ let $P_F=[QF]_+$ be the polynomial part of $QF$ at $\infty$,
and $R_F=QF-P_F$, which is analytic on $\CC\setminus[-1,1]$. In all our families $V$ is a product of powers of
$t,t-1,t+1$ whose exponents are proportional to $n$, the polynomials form a sequence $Q_n$, and $Q_0=1$, $P_{F,0}=0$.
If $V=V_1^n$ for a fixed $V_1$, then
\begin{equation}\label{eq:CT}
Q_n(z)=\CT_{h_1,h_2}\bigl[\Lambda^n\bigr],\qquad \Lambda=\frac{W(z+h_1)\,V_1(z+h_1+h_2)}{h_1h_2^2},
\end{equation}
the constant term of a Laurent polynomial in $h_1,h_2$: the constant term in $h_2$ is $\Hs{2n}V(z+h_1)=S(z+h_1)$, and then the
constant term in $h_1$ is $\Hs n(W^nS)(z)$. Equivalently $Q_n(z)=\Res_{u=z}W(u)^n(u-z)^{-n-1}S(u)$ with
$S(u)=\Res_{v=u}V(v)(v-u)^{-2n-1}$.

\subsection{Contact}\label{sec:contact}

\begin{lemma}[contact]\label{lem:contact}
Let $V=t^{e_0}(t-1)^{e_1}(t+1)^{e_{-1}}$ with $\deg V\ge2n$, and let $Q$ be as in \eqref{eq:forms}.
\begin{enumerate}
\item For every $g\in\{f_1,f_2,L\}$, $R_g(t)=O(t^{-n-1})$ at $\infty$.
\item Let $g,h\in\{f_1,f_2,L\}$ (possibly $g=h$). Suppose that for every $c\in\{-1,0,1\}$: $e_c\ge2n$ if $c\in B_g\cap B_h$,
and $e_c\ge n$ if $c$ lies in exactly one of $B_g,B_h$. Then $R_{gh}(t)=O(t^{-n-1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Gamma$ be a positively oriented contour around $[-1,1]$. For a target $F$ and $j\ge0$, the coefficient of
$t^{-j-1}$ in $R_F$ is $[t^{-1}](t^jQF)=\frac1{2\pi i}\oint_\Gamma t^jQF\,dt$, because $t^jP_F$ is a polynomial. So it
suffices to show $\oint_\Gamma t^jQF\,dt=0$ for $0\le j<n$. Since $F$ is single-valued on $\Gamma$, $n$ integrations by
parts give
\begin{equation}\label{eq:ibp1}
\oint_\Gamma t^jQF\,dt=(-1)^n\oint_\Gamma S\cdot W^n\,\Hs n(t^jF)\,dt .
\end{equation}
For $g\in\{f_1,f_2,L\}$ put $\rho_g=\frac1{n!}\partial^n(t^jg)$. Since $t^jg$ is a polynomial of degree $j-1<n$ plus
$O(1/t)$, $\rho_g$ is a rational function, $O(t^{-n-1})$ at $\infty$, with poles of order $\le n$ at the points of $B_g$
only.

(i) $W^n\rho_g$ is a polynomial, since $W^n$ vanishes to order $n$ at $0,\pm1$; so \eqref{eq:ibp1} is the integral of a
polynomial, which is $0$.

(ii) By Leibniz' rule applied to $g\cdot(t^jh)$, and since $\partial^nt^j=0$,
\[
\partial^n(t^jgh)=g\,\partial^n(t^jh)+\sum_{i\ge1}\binom ni\partial^ig\,\partial^{n-i}(t^jh)
=g\,\partial^n(t^jh)+h\,\partial^n(t^jg)+r,
\]
where $r=\sum_{i\ge1}\binom ni\partial^ig\cdot\{\text{rational part of }\partial^{n-i}(t^jh)\}$ has poles of total order
$\le i+(n-i)=n$ at each point of $B_g\cup B_h$. Hence $W^n\Hs n(t^jgh)=\alpha g+\beta h+\gamma$ with
$\alpha=W^n\rho_h$, $\beta=W^n\rho_g$ and $\gamma=W^nr/n!$ a polynomial. Also $\deg\alpha,\deg\beta\le3n-n-1=2n-1$;
$\alpha$ is regular on $\{0,\pm1\}$ and vanishes to order $\ge n$ at each $c\notin B_h$; likewise $\beta$ at each
$c\notin B_g$. The $\gamma$-term of \eqref{eq:ibp1} is the integral of a polynomial. For the $\alpha$-term, $2n$
integrations by parts give $\oint\Hs{2n}V\cdot\alpha g=\oint V\cdot\Hs{2n}(\alpha g)$. Since $\deg\alpha<2n$, every term of
$\partial^{2n}(\alpha g)=\sum_{i<2n}\binom{2n}i\partial^i\alpha\,\partial^{2n-i}g$ is rational, and at $c\in B_g$ its pole
order is at most $2n-\operatorname{ord}_c\alpha$, which is $\le n$ if $c\notin B_h$ and $\le2n$ if $c\in B_h$. By hypothesis
$V$ vanishes to at least that order at $c$, so $V\Hs{2n}(\alpha g)$ is a polynomial and its integral is $0$. The
$\beta$-term is symmetric.
\end{proof}

Since $\theta=-f_2L$ with $B_{f_2}\cap B_L=\{1\}$, Lemma~\ref{lem:contact}(ii) applies to $\theta$ when
$e_1\ge2n$ and $e_0,e_{-1}\ge n$.

\subsection{Denominators}\label{sec:denominators}

\begin{lemma}[denominators]\label{lem:denom}
Let $n\ge1$, let $V\in\ZZ[t]$ have degree $\delta$ with $2n\le\delta\le6n$, and put $\sigma=\delta-2n=\deg S$ (so
$\sigma\le4n$). Let $Q=\sum_iq_it^i$ be as in \eqref{eq:forms} and put
\[
D^{(2)}=\prod_{p\le2n}p^{2\lfloor\log_p\delta\rfloor}\prod_{2n<p\le\sigma}p,\qquad
D^{(1)}=\prod_{p\le2n}p^{\lfloor\log_p\delta\rfloor}\prod_{2n<p\le\sigma}p .
\]
\begin{enumerate}
\item \emph{(Kummer.)} If $p>2n$ and $p>\sigma$ is prime, then $p\mid q_i$ for every $i\ge p-n$. If $2n<p\le\sigma$, then
$p\mid q_i$ for every $i\ge2p$.
\item For every target $F$ of quadratic type, $D^{(2)}P_F\in\ZZ[t]$; for every target of linear type, $D^{(1)}P_F\in\ZZ[t]$.
\item If $\delta=\tau n$ with $\tau$ fixed and $\sigma\ge2n$ (that is, $\tau\ge4$), then $\frac1n\log D^{(2)}\to\tau$ as
$n\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $s_k=[t^k]S=\binom{k+2n}{2n}[t^{k+2n}]V$ for $0\le k\le\sigma$, and $q_i=\binom{i+n}{n}[t^{i+n}](W^nS)$. Every
index $k$ of $S$ that contributes to $[t^\ell](W^nS)$ satisfies $k\ge\ell-3n$.
Let $p>\max(2n,\sigma)$. If $k\ge p-2n$, then $k,2n<p\le k+2n$, so adding $k$ and $2n$ in base $p$ carries, and
$p\mid\binom{k+2n}{2n}$ by Kummer's theorem; hence $p\mid[t^\ell](W^nS)$ for $\ell\ge p+n$, and $p\mid q_i$ for $i\ge p$.
For $p-n\le i<p$, adding $i$ and $n<p$ carries, so $p\mid\binom{i+n}n$.
Let $2n<p\le\sigma$ and $i\ge2p$. Every contributing index satisfies $2p-2n\le k\le\sigma\le4n<2p$, so $k=p+k_0$ with
$0\le k_0<p$, and $k+2n\ge2p$ gives $k_0+2n\ge p$: the lowest base-$p$ digit carries and $p\mid s_k$. So $p\mid q_i$.

(ii) $P_F=\sum_jt^j\sum_{i>j}q_i\varphi_{i-j}$ with $i-j\le\deg Q=\delta$. Take a quadratic target.
For $p\le2n$, $v_p(\varphi_m)\ge-2\lfloor\log_pm\rfloor\ge-2\lfloor\log_p\delta\rfloor$.
For $p>2n$ we have $p^2\ge(2n+1)^2>6n\ge\delta$, so $v_p(a)\le1$ for $a\le\delta$. If $2n<p\le\sigma$, then
$v_p(\varphi_m)\ge-2$ with $-2$ only if $p\mid a$ and $p\mid b$, hence $m\ge2p$, $i\ge2p$ and $p\mid q_i$ by (i); so every
term has $v_p\ge-1$. If $p>\sigma$ (and $p>2n$), then $2p>\sigma+2n=\delta\ge m$, so at most one of $a,b$ is divisible by
$p$, $v_p(\varphi_m)\ge-1$, and $v_p(\varphi_m)<0$ forces $i\ge m\ge p$, hence $p\mid q_i$ by (i): $P_F$ is $p$-integral.
For $p>\delta$ every $\varphi_m$ with $m\le\delta$ is $p$-integral. The linear case is the same with one factor.

(iii) $\log D^{(2)}=2\sum_{p\le2n}\lfloor\log_p\delta\rfloor\log p+\sum_{2n<p\le\sigma}\log p=2\vartheta(2n)+
\vartheta(\sigma)-\vartheta(2n)+O(\sqrt\delta\log\delta)$ (here $\sigma\ge2n$ is used), which is $2n+\sigma+o(n)=
\delta+o(n)$ by the prime number theorem.
\end{proof}

So the cost of the common denominator $D^{(2)}$ is $\tau=\deg Q_n/n$ nats per index (for linear targets alone,
$D^{(1)}$ costs only $\sigma/n$). Every family below has $\tau\ge4$.
For $V$ with $\sigma=2n$ the second product is empty and $D^{(2)}=\prod_{p\le2n}p^{2\lfloor\log_p\delta\rfloor}$.

\begin{remark}\label{rem:sharp}
[Numerical] For the ratio-two forms of Section~\ref{sec:A} the true $p$-exponent of the common denominator of $P_{\theta,n}$
is exactly $2\lfloor\log_p2n\rfloor$ for every odd prime $p$ and every $n\le160$. For $5n/3<p\le2n$ the valuation $-2$
is attained (proved in our notes by a carry argument on the leading coefficient $q_{4n}=\binom{5n}n\binom{4n}{2n}$; not
refereed). So we see no residue-dependent saving of Chudnovsky--Rukhadze--Hata type, and the cost $4$ appears sharp for
these forms. Measured profiles for the other families show the same pattern (exponent $2$ up to $2n$, $1$ on
$(2n,\sigma]$, $0$ above).
\end{remark}

\subsection{An a priori bound}\label{sec:apriori}

\begin{lemma}\label{lem:apriori}
Suppose $Q_k(t)=\CT_{h_1,h_2}[\Lambda_t^k]$ for a Laurent polynomial $\Lambda_t$ in $(h_1,h_2)$ whose coefficients are polynomials
in $t$, and that $R_{F,k}=O(t^{-\varsigma k-1})$ for a target $F$ and an integer $\varsigma\ge1$. Let $r>1$ and
$M_r\ge\max\{|\Lambda_t(h_1,h_2)|:|t|\le r,\ |h_1|=|h_2|=1\}$. Then for every real $z>r$ and every $k\ge0$,
\[
|R_{F,k}(z)|\le C_{F,r}(z)\Bigl(\frac{r^\varsigma M_r}{z^\varsigma}\Bigr)^k,\qquad
C_{F,r}(z)=\frac{r\max_{|t|=r}|F(t)|}{z-r} .
\]
In particular $\limsup_k|R_{F,k}(z)|^{1/k}\le r^\varsigma M_r/z^\varsigma$.
\end{lemma}

\begin{proof}
The function $t^{\varsigma k}R_{F,k}(t)$ is analytic for $|t|\ge r$ and $O(1/t)$ at $\infty$, so by Cauchy's formula for
the exterior of the circle, $z^{\varsigma k}R_{F,k}(z)=\frac1{2\pi i}\oint_{|t|=r}t^{\varsigma k}R_{F,k}(t)\frac{dt}{z-t}$.
The part $t^{\varsigma k}P_{F,k}(t)/(z-t)$ is analytic in $|t|\le r$ and integrates to $0$, so
$R_{F,k}(z)=\frac1{2\pi i}\oint_{|t|=r}Q_k(t)F(t)(t/z)^{\varsigma k}\frac{dt}{z-t}$. Cauchy's estimate for the constant
term on $|h_1|=|h_2|=1$ gives $|Q_k(t)|\le M_r^k$ for $|t|\le r$.
\end{proof}

\subsection{Recurrences}\label{sec:rec}
In each family, $Q_k(z)$ satisfies a linear recurrence
\begin{equation}\label{eq:rec}
\sum_{i=0}^{\varrho}C_i(k,z)\,Q_{k+i}(z)=0\qquad(k\ge0),
\end{equation}
an identity in $\QQ[z]$ for each integer $k\ge0$, with $C_i\in\ZZ[k,z]$. We write $\mathsf L$ for the operator
$(X_k)\mapsto(\sum_iC_i(k,z)X_{k+i})_k$.

\begin{lemma}[transfer]\label{lem:transfer}
Assume \eqref{eq:rec} holds for all $k\ge0$, that $\deg_zC_i\le\zeta_i$, and that $R_{F,k}=O(z^{-\varsigma k-1})$ for a
target $F$. Put $\mu=\max_i(\zeta_i-\varsigma i)$. Then $\mathsf L(P_F)_k=0$ and $\mathsf L(R_F)_k=0$ in $\QQ[z]$ for
every $k$ with $\varsigma k+1>\mu$. If moreover $\mathsf L(P_F)_k=0$ is verified for the finitely many remaining $k$, then
$\mathsf L(P_F)=\mathsf L(R_F)=0$ for all $k\ge0$, as identities in $z$, hence at every point $z$.
\end{lemma}

\begin{proof}
As Laurent series in $1/z$, $\mathsf L(R_F)_k=\mathsf L(Q)_kF-\mathsf L(P_F)_k=-\mathsf L(P_F)_k$ is a polynomial in
$z$, and its $i$-th term is $O(z^{\zeta_i-\varsigma(k+i)-1})$, so it is $O(z^{\mu-\varsigma k-1})$ and vanishes when
$\mu-\varsigma k-1<0$.
\end{proof}

The recurrences \eqref{eq:rec} are proved by one of two kinds of certificate.

\emph{(a) A bivariate telescoping certificate} (Section~\ref{sec:A}). With $\Lambda$ as in \eqref{eq:CT},
$\vartheta_1=h_1\partial_{h_1}$ and $\vartheta_2=h_2\partial_{h_2}$, Laurent polynomials $A,B$ in $(h_1,h_2)$ over $\QQ[n,z]$ and a
nonzero $d(n)\in\ZZ[n]$ with
\begin{equation}\label{eq:cert2}
d(n)\sum_{i=0}^{\varrho}c_i(n,z)\Lambda^{i+1}=n\,\vartheta_1(\Lambda)A+\Lambda\,\vartheta_1(A)+n\,\vartheta_2(\Lambda)B+
\Lambda\,\vartheta_2(B).
\end{equation}
Multiplying by $\Lambda^{n-1}$ ($n\ge1$) gives $d(n)\sum_ic_i\Lambda^{n+i}=\vartheta_1(\Lambda^nA)+\vartheta_2(\Lambda^nB)$,
and the constant term of $\vartheta_1$ or $\vartheta_2$ of any Laurent polynomial is $0$. So $d(n)\sum_ic_iQ_{n+i}(z)=0$,
which is \eqref{eq:rec} for every $n\ge1$ with $d(n)\ne0$.

\emph{(b) A two-step certificate} (Sections~\ref{sec:A125}--\ref{sec:C6}). Write $S_k(u)=\Res_{v=u}\Phi$ with
$\Phi=V_k(v)(v-u)^{-2n-1}$ (here $V_k=V$ for index $k$), $w=v-u$ and $\nabla g=\partial_v(g\Phi)/\Phi$, so
that $\Res_{v=u}(\nabla g)\Phi=0$ for $g$ meromorphic at $v=u$, and $\partial_u^j\Phi=(2n+1)_jw^{-j}\Phi$.
\emph{Step A} consists of two identities of rational functions in $(k,u,v)$, of the form
$\sum_ja_j(k,u)(2n+1)_jw^{-j}=\nabla(\cdot)$ and $\Phi_{k+1}/\Phi_k-\sum_jb_j(k,u)(2n+1)_jw^{-j}=\nabla(\cdot)$,
where $\Phi_k$ is $\Phi$ at index $k$; taking residues
at $v=u$ gives a differential equation $\sum_ja_jS_k^{(j)}=0$ and a shift relation $S_{k+1}=\sum_jb_jS_k^{(j)}$.
\emph{Step B} uses the basis $B_{(a,\ell)}=E_k(u-z)^aS_k^{(\ell)}$, $E_k=W(u)^{n}(u-z)^{-n-1}$, of a module over
$\QQ(k,z)$ ($0\le a\le2$, $\ell$ below the order of the differential equation), and identities
\[
E_{k+1}(u-z)^aS_{k+1}^{(\ell)}=\sum_{(a',\ell')}A_{(a,\ell),(a',\ell')}(k,z)B_{(a',\ell')}+\partial_u\Bigl(E_k\sum_l
\gamma_lS_k^{(l)}\Bigr),
\]
verified as identities of rational functions in $(k,z,u)$ after reduction by the differential equation. Taking residues at
$u=z$ gives $Y_{k+1}(z)=A(k,z)Y_k(z)$ for the vector $Y_k=(\Res_{u=z}B_{(a,\ell)})$, whose first entry is $Q_k(z)$.
\emph{Step C}: with the row vectors $r_i(k)=e_{(0,0)}A(k+i-1)\cdots A(k)$ we have $Q_{k+i}(z)=r_i(k)Y_k(z)$, and the scalar
recurrence is certified by the identity $\sum_iC_i(k,z)r_i(k)=0$ in $\QQ(k,z)^{\dim}$. The finitely many $k$ at which a
denominator of $A$ vanishes are covered by direct exact checks of \eqref{eq:rec} on the explicit polynomials.

In both cases the search for the certificate (modular linear algebra, interpolation, Chinese remaindering, rational
reconstruction) is not part of the proof; only the final exact identity check is.

\subsection{Pituk's theorem and the criterion}\label{sec:criterion}

\begin{htheorem}[Pituk {\cite[Thm.~2]{Pit02}}; restated in {\cite[Thm.~6.2]{HMW24}}, {\cite[\S4]{IW23}}]\label{thm:pituk}
Let $x(k+\varrho)+\sum_{i<\varrho}p_i(k)x(k+i)=0$ for all large $k$, with $p_i(k)\to p_i\in\CC$. Then either $x(k)=0$ for
all large $k$, or $\limsup_k|x(k)|^{1/k}=|\lambda|$ for some root $\lambda$ of $\lambda^\varrho+\sum_{i<\varrho}p_i\lambda^i$.
\end{htheorem}

No condition on $p_0$ or on the moduli of the roots is needed; $\limsup$ cannot be replaced by $\lim$ \cite{HMW24}.

\begin{htheorem}[criterion]\label{thm:criterion}
Let $z\ge2$ be an integer and $\cF=\{F_1,\dots,F_s\}$ a set of targets. Suppose that for $k\ge0$ there are polynomials
$Q_k\in\ZZ[t]$ with $Q_0=1$, and that, writing $P_{j,k}=P_{F_j,k}(z)$ and $R_{j,k}=R_{F_j,k}(z)$:
\begin{enumerate}
\item[(H1)] \emph{(integrality)} there are integers $D_k\ge1$ and $e_k\ge0$ such that $D_kQ_k(z)$ and all $D_kP_{j,k}$ are
integers divisible by $2^{e_k}$, and $\frac1k(\log D_k-e_k\log2)\to\gamma$;
\item[(H2)] \emph{(recurrence)} the sequences $Q_k(z)$ and $P_{j,k}$ satisfy \eqref{eq:rec} for all $k\ge0$, where
$C_i(k)=C_i(k,z)\in\QQ[k]$ have degree $\le d$ in $k$, $C_\varrho$ has degree exactly $d$, and $C_0(k)\ne0$, $C_\varrho(k)\ne0$
for every integer $k\ge0$; let $\chi(\lambda)=\sum_i[k^d]C_i\cdot\lambda^i$;
\item[(H3)] \emph{(a priori bound)} $\limsup_k|R_{j,k}|^{1/k}\le\beta$ for every $j$;
\item[(H4)] \emph{(roots)} every root $\lambda$ of $\chi$ satisfies $|\lambda|<\rho$ or $|\lambda|>\beta$, where
$\rho\le e^{-\gamma}$;
\item[(H5)] \emph{(determinant)} $\det\bigl[Q_k(z),P_{1,k},\dots,P_{s,k}\bigr]_{k=0,\dots,s}\ne0$.
\end{enumerate}
Then $1,F_1(z),\dots,F_s(z)$ are linearly independent over $\QQ$. If $s=1$ and $F_1(z)\ne0$, (H5) may be omitted.
\end{htheorem}

\begin{proof}
Suppose $a+\sum_jb_jF_j(z)=0$ with integers $a,b_j$. Put $X_k=\sum_jb_jR_{j,k}$. Since $R_{j,k}=Q_k(z)F_j(z)-P_{j,k}$,
\[
X_k=-\Bigl(aQ_k(z)+\sum_jb_jP_{j,k}\Bigr).
\]
By (H1), $J_k=D_kX_k/2^{e_k}$ is an integer. By (H2) and linearity, $\mathsf L(X)=0$. By (H3),
$\limsup|X_k|^{1/k}\le\beta$. Divide the recurrence by $C_\varrho(k)$; the coefficients tend to $[k^d]C_i/[k^d]C_\varrho$, so
Theorem~\ref{thm:pituk} applies with characteristic polynomial $\chi/[k^d]C_\varrho$. Either $X_k=0$ for all large $k$, or
$\limsup|X_k|^{1/k}=|\lambda|$ for a root $\lambda$ of $\chi$ with $|\lambda|\le\beta$; by (H4) then $|\lambda|<\rho\le
e^{-\gamma}$, and $\limsup\frac1k\log|J_k|\le\gamma+\log|\lambda|<0$, so the integers $J_k$, and hence $X_k$, vanish for all
large $k$. In either
case $X_k=0$ for $k\ge k_1$. Since $C_0(k)\ne0$ for every $k\ge0$, the recurrence at $k=k_1-1,\dots,0$ gives $X_k=0$ for all
$k\ge0$. Then $aQ_k(z)+\sum_jb_jP_{j,k}=0$ for $k=0,\dots,s$, and (H5) gives $a=b_j=0$. If $s=1$, then $X_0=b_1R_{1,0}=
b_1F_1(z)$ since $Q_0=1$ and $P_{1,0}=0$; so $b_1=0$ and then $a=0$.
\end{proof}

In (H4) we verify, in every family, two counts: $\chi$ has exactly $\varrho-1$ roots in $|\lambda|<\rho$, and exactly
$\varrho-1$ roots in $|\lambda|<\beta'$ for some $\beta'>\beta$. These imply (H4): if $\rho<\beta'$ the two discs hold the
same $\varrho-1$ roots and the last root has modulus $\ge\beta'>\beta$; if $\beta'\le\rho$, the last root lies outside both
discs.

\subsection{Root certificates}\label{sec:rootcert}
Three methods are used. (a) \emph{Rouch\'e with positivity}: on a circle $|\lambda|=\rho$ one coefficient term of
$\chi_z$ dominates the sum of the moduli of the others; for $z$ in a half-line this is checked by positivity of the
coefficients of a polynomial in $s=z-z_0$. (b) \emph{Arb boxes}: on a bounded $z$-interval, ball arithmetic shows
$\chi_z(\lambda)\ne0$ on $|\lambda|=\rho$ over a finite cover of $[z_1,z_2]\times[0,2\pi)$ by boxes; since the leading
coefficient of $\chi_z$ is a nonzero constant, the roots move continuously and the count is constant on the interval,
and it is taken at one point by certified root isolation. (c) \emph{Resultants}:

\begin{lemma}\label{lem:resultant}
Let $\chi_z(\lambda)=\sum_{i=0}^\varrho a_i(z)\lambda^i$ with $a_i\in\RR[z]$ and $a_\varrho$ a nonzero constant, let $\rho>0$,
and let $G(z)=\Res_\lambda\bigl(\chi_z(\lambda),\lambda^\varrho\chi_z(\rho^2/\lambda)\bigr)$. If $G$ has no zero on an interval
$I\subset\RR$, then for $z\in I$ no root of $\chi_z$ lies on $|\lambda|=\rho$, and the number of roots in $|\lambda|<\rho$
is constant on $I$.
\end{lemma}

\begin{proof}
If $\chi_z(\lambda)=0$ with $|\lambda|=\rho$ and $z$ real, then $\chi_z(\bar\lambda)=0$ and $\bar\lambda=\rho^2/\lambda$, so
$\lambda$ is a common root of the two polynomials and $G(z)=0$. The roots depend continuously on $z$ because $a_\varrho$ is
a nonzero constant.
\end{proof}

If all coefficients of $G(z_0+s)$ have the same sign and $G(z_0)\ne0$, then $G$ has no zero on $[z_0,\infty)$. For a
radius $\mu/z$ we apply the lemma to $z^\varrho\chi_z(\nu/z)$, a polynomial in $\nu$ with polynomial coefficients and
constant leading coefficient, on $|\nu|=\mu$.

\subsection{The five families}\label{sec:table}
Table~\ref{tab:params} lists the parameters; the remaining sections supply the certificates. In every family the contact
order is $\varsigma k$ with $\varsigma=1$ (index $n$), except the shape $(2;1,2,\frac54)$, where the natural index is
$m=n/4$ and $\varsigma=4$. The ``margin'' is $\gamma+\log\max|\lambda_i|$ at the least admissible $z$, where the maximum
is over the small roots; it enters only through limits.

\begin{table}[ht]
\caption{The five families. Here $z=N+1$; $\gamma$ is the cost per index (Lemma~\ref{lem:denom}, minus $\log2$ in the
$2$-adic case); $\rho\le e^{-\gamma}$ and $\beta'$ are the certified radii of (H4).}\label{tab:params}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{llllll}
\toprule
family & section & $V$ & $\cF$ & order & $\gamma$\\
\midrule
II & \S\ref{sec:A} & $t^n(t-1)^{2n}(t+1)^n$ & $\cF_{\rm II}$ & 5 & 4\\
II$_2$ & \S\ref{sec:twoadic} & same & $\cF_{\rm II}$ & 5 & $4-\log2$\\
II$'$ & \S\ref{sec:A125} & $t^{4m}(t-1)^{8m}(t+1)^{5m}$ & $\cF_{\rm II}$ & 6 & 17\\
S & \S\ref{sec:S2} & $(t^2-1)^{2n}$ & $\cF_{\rm S}$ & 5 & 4\\
B & \S\ref{sec:C5b} & $t^n(t^2-1)^{2n}$ & $\cF_{\rm B}$ & 6 & 5\\
C & \S\ref{sec:C6} & $(t^3-t)^{2n}$ & $\cF_{\rm C}$ & 7 & 6\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{lllll}
\toprule
family & $\rho$ & $\beta'$ & $z$-range & margin\\
\midrule
II & $e^{-4}$ & $4000/z$ & $z\ge104$ & $-0.0012$\\
II$_2$ & $2e^{-4}$ & $4000/z$ & odd $z\in[53,103]$ & $-0.0313$\\
II$'$ & $e^{-17}$ & $5.8\cdot10^{14}/z^4$ & $z\in[85,103]$ & $-0.0202$\\
S & $9157/500000$ & $4700/z$ & $z\ge59$ & $-0.00018$\\
B & $673/100000$ & $14000/z$ & $z\ge89$ & $-0.0027$\\
C & $2/807$ & $42000/z$ & $z\ge152$ & $-0.00105$\\
\bottomrule
\end{tabular}
\end{table}

The contact hypotheses of Lemma~\ref{lem:contact} hold in each case: for $\theta=-f_2L$ one needs $(e_0,e_1,e_{-1})\ge
(n,2n,n)$; for $L^2$, $e_{\pm1}\ge2n$; for $f_2L$, $(e_0,e_1,e_{-1})\ge(n,2n,n)$; for $f_1^2$, $e_0,e_{-1}\ge2n$; for
$f_2^2$, $e_0,e_1\ge2n$; for $f_1f_2$, $e_0\ge2n$ and $e_{\pm1}\ge n$. In the notation of the shape scans of our working
notes, a family $(B;b_0,b_1,b_2)$ has $V=t^{b_0n}(t-1)^{b_1n}(t+1)^{b_2n}$ under $\partial^{Bn}$; family II is
$(2;1,2,1)$ and II$'$ is $(2;1,2,\frac54)$.

\section{The ratio-two forms: Theorems~\ref{thm:ratio2} and~\ref{thm:fourterm} for \texorpdfstring{$N\ge103$}{N>=103}}\label{sec:A}

In this section $V_1=t(t-1)^2(t+1)$, $V=V_1^n=t^n(t-1)^{2n}(t+1)^n$,
\[
S_n=\Hs{2n}V_1^n,\qquad Q_n=\Hs n\bigl[W^nS_n\bigr]\in\ZZ[t],\qquad \deg Q_n=4n,
\]
and $Q_n(z)=\CT_{h_1,h_2}[\Lambda^n]$ with $\Lambda=W(z+h_1)V_1(z+h_1+h_2)/(h_1h_2^2)$ by \eqref{eq:CT}. The targets are
$\cF_{\rm II}=\{f_1,f_2,\theta\}$, and we write $P_{F,n}$, $R_{F,n}$; $P_n=P_{\theta,n}$ and $R_n=R_{\theta,n}$.

\begin{lemma}\label{lem:A-basic}
\begin{enumerate}
\item $R_{F,n}(t)=O(t^{-n-1})$ for $F\in\{f_1,f_2,\theta\}$.
\item Put $D_n=\prod_{p\le2n}p^{2\lfloor\log_p4n\rfloor}$ and $D_n'=\prod_{p\le2n}p^{\lfloor\log_p4n\rfloor}$, so that
$D_n=D_n'^2$. Then $D_nP_{\theta,n}\in\ZZ[t]$, $D_n'P_{f_i,n}\in\ZZ[t]$ for $i=1,2$, and $\frac1n\log D_n\to4$.
\item For $r>1$, real $z>r$ and $F\in\cF_{\rm II}$: $|R_{F,n}(z)|\le C_{F,r}(z)(K_r/z)^n$ with
$K_r=r(r+1)(r+2)^3(r+3)^3$. In particular $K_r\to3456$ as $r\to1$, and $K_{1.01}=3569.9<4000$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is Lemma~\ref{lem:contact} with $(e_0,e_1,e_{-1})=(n,2n,n)$. (ii) is Lemma~\ref{lem:denom} with $\delta=4n$, $\sigma=2n$.
(iii) is Lemma~\ref{lem:apriori} with $\varsigma=1$: for $|t|\le r$ and $|h_1|=|h_2|=1$ we have $|W(t+h_1)|\le(r+1)(r+2)^2$ and
$|V_1(t+h_1+h_2)|\le(r+2)(r+3)^3$.
\end{proof}

[Exact checks, not used.] The contact is at least $n+1$ for $\theta$ up to $n=512$ by exact series, and exactly $n+1$
for $f_1,f_2$ for $n\le80$; the denominators of (ii) were checked for $n\le150$.

\subsection{The recurrence}

\begin{proposition}\label{prop:A-rec}
There are $c_0,\dots,c_5\in\ZZ[n,z]$, of degree $18$ in $n$ and of degrees $(6,7,8,9,10,6)$ in $z$, with coefficients of
at most $83$ bits (file \file{ratio2/cert/rec\_C.pkl}), such that
\[
\sum_{i=0}^5c_i(n,z)Q_{n+i}(z)=0\qquad\text{in }\QQ[z],\ \text{for every }n\ge0.
\]
Moreover:
\begin{enumerate}
\item $c_0=-256(2n+1)(2n+3)(n+1)^2(n+2)^2\,g_0(n,z)$ and $c_5=4(2n+5)(2n+7)(n+5)^2(2n+9)^2\,g_5(n,z)$, where $g_0,g_5$ have
degree $12$ in $n$ and $6$ in $z$, and all $91$ coefficients of $g_0(n,53+s)$ and of $g_5(n,53+s)$, as polynomials in
$(n,s)$, are positive. Hence $c_0(n,z)\ne0$ and $c_5(n,z)\ne0$ for all real $n\ge0$ and $z\ge53$.
\item $\sum_i[n^{18}]c_i\cdot\lambda^i=\kappa(z)\chi_z(\lambda)$, where
\begin{multline*}
\kappa(z)=(3425z+3136)\\
\times(5775425z^5-13980709z^4+11418970z^3+905158z^2-3411979z+288463),
\end{multline*}
$\kappa(53+s)$ has coefficients of one sign, $[n^{18}]c_5=64\kappa(z)$, and
\begin{gather*}
\chi_z(\lambda)=64\lambda^5-4A_4\lambda^4-4A_3\lambda^3-A_2\lambda^2-64(129z-77)\lambda-1024,\\
A_4=3125z^4-1250z^3-2575z^2+768z+108,\\
A_3=8772z^3-10191z^2+1290z-451,\qquad A_2=25241z^2-27778z+3753.
\end{gather*}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The certificate.} Let $d(n)=\prod_{j\in J}(6n+j)$ with $J=\{0,\dots,14\}\cup\{16,\dots,20\}\cup\{22,\dots,26\}\cup
\{28,29\}$. The file \file{ratio2/cert/cert\_exact.pkl} contains Laurent polynomials $A,B$ in $(h_1,h_2)$ with coefficients
in $\QQ[n,z]$ ($729$ nonzero columns; numerators of at most $228$ bits) such that \eqref{eq:cert2} holds with these
$c_i$ and $d$. The script \file{verify\_cert.py} checks \eqref{eq:cert2} in exact rational arithmetic, comparing all
$800$ Laurent monomials. The coefficients in $\QQ[n,z]$ are compared through the Kronecker substitution $n\mapsto X$,
$z\mapsto X^{64}$, which is injective here because every $n$-degree that occurs is at most $45<64$. The result is $0$
mismatches. By Section~\ref{sec:rec}(a), and since $d(n)>0$ for $n\ge1$, the recurrence holds for every $n\ge1$. The case
$n=0$, and as an independent check all $0\le n\le150$, were verified as exact identities in $\QQ[z]$ on the explicit
polynomials (\file{recverify.py}).

\emph{The rest.} The factorisations, degrees, positivity and the identity in (ii) are exact polynomial computations
(\file{hyp\_check.py}, which also verifies the hash of \file{rec\_C.pkl}).
\end{proof}

\begin{pcorollary}\label{cor:A-rec}
For $F\in\cF_{\rm II}$ and every $n\ge0$: $\sum_ic_i(n,z)P_{F,n+i}(z)=0$ and $\sum_ic_i(n,z)R_{F,n+i}(z)=0$.
\end{pcorollary}

\begin{proof}
Lemma~\ref{lem:transfer} with $\varsigma=1$ and $\mu=\max_i(\deg_zc_i-i)=6$ gives the claim for $n\ge6$. For $n\le40$ the
identities $\sum_ic_iP_{F,n+i}=0$ were verified exactly in $\QQ[z]$ for $F=f_1,f_2,\theta$ (\file{check\_forms.py}).
\end{proof}

\begin{remark}\label{rem:A-numerics}
[Numerical; not used.] The roots of $\chi_z$ are exactly the critical values of $\Lambda$ (at $z=5$ they agree to $15$
digits), and the recurrence annihilates $R_n(z)$ to $10^{-1000}$ at $z=5,65,129$. The dominant small root $\lambda_4(z)$ is
real; at $z=104$ the moduli of the roots are $e^{-5.92}$, $e^{-5.58}$ (a complex pair), $e^{-4.0012}$ and $e^{23.85}$. The
quantity $\log|\lambda_4(z)|+\log z$ increases from $0.6432$ at $z=104$ to $0.65477$ as $z\to\infty$, the latter being
$\log|\mu|$ for the relevant root $\mu$ of $12500\mu^4+35088\mu^3+25241\mu^2+8256\mu+1024$. Numerically $R_{f_1,n}(104)$ and
$R_{\theta,n}(104)$ follow $\lambda_4$, while $R_{f_2,n}(104)$ decays like the complex pair.
\end{remark}

\subsection{The roots}

\begin{proposition}\label{prop:A-roots}
For every real $z\ge104$: (a) $\chi_z$ has exactly $4$ roots in $|\lambda|<e^{-4}$; (b) $\chi_z$ has exactly $4$ roots in
$|\lambda|<4000/z$.
\end{proposition}

\begin{proof}
For $z\ge104$ the polynomials $A_4,A_3,A_2$ and $129z-77$ are positive. (a) For $z\ge188$ we apply Rouch\'e's theorem with
the term $4A_4\lambda^4$ on $|\lambda|=\rho=e^{-4}$: the inequality $4A_4\rho^4>64\rho^5+4A_3\rho^3+A_2\rho^2+
64(129z-77)\rho+1024$ holds because, with rational enclosures of $e^{-4}$, the difference of the two sides is a
polynomial in $s=z-188$ with positive coefficients. For $z\in[104,188]$, $6146$ Arb boxes in $(z,\arg\lambda)$ (at
$200$ bits) show that $\chi_z\ne0$ on $|\lambda|=e^{-4}$; since the leading coefficient $64$ is constant, the number of roots
in the disc is constant on $[104,188]$, and it is $4$ at $z=188$. (b) Rouch\'e with the term $4A_4\lambda^4$ on
$|\lambda|=4000/z$; after multiplication by a power of $z$ the required inequality is a polynomial in $s=z-104$ with
positive coefficients (\file{rootcert.py}; the same check at $z=53+s$ is in \file{hyp\_check.py}).
\end{proof}

Numerically $\log|\lambda_4(104)|=-4.00118$ and $\log|\lambda_4(103)|=-3.99163$ (Arb): $z=104$ is the least integer for
which (a) holds. At $z=104$, $|\lambda_5|\approx2.3\cdot10^{10}$.

\subsection{The determinant}

\begin{lemma}\label{lem:A-det}
$\Delta(t):=\det\bigl[Q_n(t),P_{f_1,n}(t),P_{f_2,n}(t),P_{\theta,n}(t)\bigr]_{n=0,1,2,3}$ equals
\begin{multline*}
-\tfrac1{675}\bigl(88288200t^6-200412030t^5+142832508t^4\\
+37721844t^3-49389216t^2-2701214t+537872\bigr).
\end{multline*}
All coefficients of $\Delta(53+s)$ are negative; hence $\Delta(z)<0$ for every real $z\ge53$. The real roots of $\Delta$ are
$\approx-0.479$, $-0.132$, $0.083$, $0.750$.
\end{lemma}

\begin{proof}
Exact computation (\file{det4.py}, \file{det\_s125.py}, two independent implementations). For instance
$\Delta(104+s)=-(109291171069707975904+6328382704556914018\,s+\dots+88288200\,s^6)/675$.
\end{proof}

Since row $n=0$ is $(1,0,0,0)$, $\Delta$ is the $3\times3$ determinant of the $P_{F,n}$, $n=1,2,3$. In the
$\lambda$-coordinates of Section~\ref{sec:coords} the determinant is the same, since $\det T=1$.

\subsection{Proofs for \texorpdfstring{$N\ge103$}{N>=103}}
Let $z=N+1\ge104$. We apply Theorem~\ref{thm:criterion} with index $n$, $D_n$ from Lemma~\ref{lem:A-basic}(ii), $e_n=0$,
$\gamma=4$; (H2) by Proposition~\ref{prop:A-rec} and Corollary~\ref{cor:A-rec} (all $\deg_nc_i=18$, $[n^{18}]c_5=64\kappa(z)
\ne0$, $c_0,c_5\ne0$ for integers $n\ge0$), with $\chi=\kappa(z)\chi_z$; (H3) with $\beta=K_{1.01}/z<4000/z$
(Lemma~\ref{lem:A-basic}(iii)); (H4) with $\rho=e^{-4}$ and $\beta'=4000/z$ (Proposition~\ref{prop:A-roots}).
\begin{itemize}
\item For Theorem~\ref{thm:ratio2}: $\cF=\{\theta\}$ and $\theta(z)=\theta_N>0$, so (H5) is not needed.
\item For Theorem~\ref{thm:fourterm}: $\cF=\cF_{\rm II}$, the common denominator is $D_n$ since $D_n'\mid D_n$, and (H5) is
Lemma~\ref{lem:A-det}.
\end{itemize}
The margin is $4+\log|\lambda_4(104)|=-0.0012$ per index; it enters only through limits.

\begin{remark}[the Lean proof]\label{rem:lean}
The Lean~4 proof of Theorem~\ref{thm:ratio2} for $N\ge103$ follows this section with the four departures listed in
its README, each making the formal proof simpler. (1) Pituk's theorem is replaced by an elementary dichotomy (``cone'')
lemma: a solution of the recurrence that is $O(4096^n)$ a priori and not eventually $0$ is $O(s^n)$ with
$s=0.01831<e^{-4}$. (2) Rouch\'e with Arb boxes is replaced by an exact factorisation of the characteristic polynomial as
$64(\lambda-\mu)(\lambda-\nu)\cdot c(\lambda)$, with $\mu\ge10^6$, $|\nu|\le0.0183$ and the roots of the cubic $c$ inside
the disc of radius $0.0183$, together with Cauchy's root bound, proved for every real $z\ge104$. (3)
Lemma~\ref{lem:A-basic}(iii) is used only in the crude form $|R_n(z)|\le C\cdot4096^n$; any rate below
$|\lambda_5|\approx195z^4$ would do. (4) The certificate \eqref{eq:cert2}, with
$718{,}763$ coefficients, is checked by the kernel: each identity is evaluated at the single point
$(n,z)=(2^{280},2^{280\cdot48})$ in natural-number arithmetic, and a Kronecker-substitution lemma with proved degree and
size bounds lifts this to the polynomial identity. The prime number theorem is used through a port of the
PrimeNumberTheoremAnd project. A full build takes about $20$ minutes with Mathlib cached. The Lean proof is in the root of the repository
\repourl{}, tag \texttt{v1}.

The four-term statement of Theorem~\ref{thm:fourterm} for $N\ge103$ reuses this proof (same forms, recurrence, roots
and cone lemma) and adds the contact and integrality of the forms for $f_1,f_2$, the base cases $n\le5$ and the
$4\times4$ determinant. The proof of Theorem~\ref{thm:C6} follows Section~\ref{sec:C6} with three departures:
Pituk's theorem is replaced by a growth lemma for recurrences of any order (the small roots are handled by a cascade
of first differences and the large root by the cone argument above); the root certificate is replaced by a
Schur--Cohn argument, valid for every real $z\ge152$, that excludes roots with $2/807\le|w|<807^6/1024$, together with
the intermediate value theorem for the large root; and the order-$7$ recurrence is checked as an identity in $n$ at
$89$ values of $z$, which suffices since its degree in $z$ is at most $88$. Together they add about $85$ minutes of
build time.
\end{remark}

\section{A \texorpdfstring{$2$}{2}-adic gain at odd points: even \texorpdfstring{$N\ge52$}{N>=52}}\label{sec:twoadic}

We keep the forms of Section~\ref{sec:A}. For even $N$ the point $z=N+1$ is odd, and the integer forms gain a factor
$2^{n-2}$.

\emph{Notation.} Write $t=1+2w$, so that the odd integers are the values of $t$ at $w\in\ZZ$. For $g\in\QQ[t]$ let
$\gn g=\min_jv_2\bigl([w^j]g(1+2w)\bigr)$, the $2$-adic Gauss valuation on the disc $1+2\ZZ_2$. Put
$g[x,t]=(g(t)-g(x))/(t-x)$, let $\int_a^bg(x)\,dx$ denote the formal integral $G(b)-G(a)$ of a polynomial ($G$ an
antiderivative), and let $\Hh$ be the harmonic transform $t^i\mapsto H_it^i$, $H_i=\sum_{k\le i}1/k$. Write
$\Theta =W^nS_n$, so $Q_n=\Hs n\Theta$.

\emph{Elementary facts.}
\begin{itemize}
\item[(G1)] $\gn{gh}=\gn g+\gn h$ (Gauss' lemma); since $\gn t=0$, $\gn{h/t}=\gn h$ if $t\mid h$.
\item[(G2)] $\gn{\Hs kg}\ge\gn g-k$, because $d/dt=\frac12d/dw$ and $\frac1{k!}(d/dw)^k$ preserves $\ZZ_2[w]$.
\item[(G3)] $\gn g\ge\min_iv_2([t^i]g)$, because $(1+2w)^i\in\ZZ[w]$.
\item[(G4)] $v_2(g(z))\ge\gn g$ for every odd integer $z$.
\item[(G5)] $\Hh g(t)=\int_0^tg[x,t]\,dx$. Substituting $x=1+2\xi$ gives $\int_1^tg[x,t]\,dx=\sum_k\hat g_kH_kw^k$,
where $\hat g(\xi)=g(1+2\xi)=\sum_k\hat g_k\xi^k$. Hence
$\gn{\int_1^tg[x,t]dx}\ge\gn g-\lfloor\log_2\deg g\rfloor$.
\end{itemize}

\begin{lemma}[Lemma T]\label{lem:T}
For every odd integer $z$ and every $n\ge1$:
\begin{enumerate}
\item $v_2(Q_n(z))\ge2n$;
\item $v_2(P_n(z))\ge n-1-\lfloor\log_25n\rfloor-\lfloor\log_2(4n-1)\rfloor$;
\item for $n\ge2$, $2^{n-2}$ divides the integers $D_nQ_n(z)$ and $D_nP_n(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 0 (sizes on the odd disc).} $W(1+2w)=4w(1+w)(1+2w)$ and $V_1(1+2w)=8w^2(1+w)(1+2w)$, so $\gn{W^n}=2n$ and
$\gn{V_1^n}=3n$. By (G2), $\gn{S_n}\ge n$, so $\gn \Theta \ge3n$ and $\gn{Q_n}\ge2n$. With (G4) this is (i).

\emph{Step 1 (splitting $\Theta$).} $\Theta=UM$ with $U=(t^2-1)^n$ and $M=t^nS_n\in\ZZ[t]$, $\deg M=3n$. Since
$(UM)[x,t]=U(t)M[x,t]+M(x)U[x,t]$, (G5) gives $\Hh \Theta =U\cdot\Hh M+\mathrm{Comm}$ with $\mathrm{Comm}(t)=\int_0^tM(x)U[x,t]\,dx$.
From $U(t)-U(x)=(t^2-x^2)\sum_{a+b=n-1}(t^2-1)^a(x^2-1)^b$,
\begin{gather*}
\mathrm{Comm}=\sum_{a+b=n-1}(t^2-1)^a\bigl[t\,\Omega_b(t)+\Omega_b'(t)\bigr],\\
\Omega_b(t)=\int_0^tM(x)(x^2-1)^bdx,\qquad\Omega_b'(t)=\int_0^txM(x)(x^2-1)^bdx .
\end{gather*}

\emph{Step 2 (the constants vanish).} Let $c_b=\Omega_b(1)$ and $c_b'=\Omega_b'(1)$. Then $c_b=0$ if $2b<n$ and $c_b'=0$ if
$2b+1<n$. Indeed $c=\int_0^1\psi\cdot\Hs{2n}V\,dx$ with $\psi=x^{n+\varepsilon}(x^2-1)^b$, $\varepsilon\in\{0,1\}$. Integrate by
parts $2n$ times. The boundary terms $\psi^{(r)}V^{(2n-1-r)}$ vanish at $x=1$, where $V$ has a zero of order $2n$, and at
$x=0$, where $V^{(j)}(0)=0$ for $j<n$ and $\psi^{(r)}(0)=0$ for $r<n$ (one of the two holds for each $r$). So
$c=\frac1{(2n)!}\int_0^1\psi^{(2n)}V\,dx$, which is $0$ when $\deg\psi=n+\varepsilon+2b<2n$. This is where the inner factors
$t^n(t-1)^{2n}$ of $V$ are used.

\emph{Step 3 ($\Hh \Theta$ is ``low degree plus small'').} We show $\Hh \Theta (1+2w)=E(w)+Y(w)$ with $\deg E\le n-1$ and
$\gn Y\ge2n-1-\lfloor\log_25n\rfloor$.
The term $U\cdot\Hh M$: $U(1+2w)=4^nw^n(1+w)^n$ and $\gn{\Hh M}\ge-\lfloor\log_23n\rfloor$ by (G3), so
$\gn{U\cdot\Hh M}\ge2n-\lfloor\log_23n\rfloor$.
Next, $\Omega_b(1+2w)=c_b+\tilde\Omega_b(w)$ with
$\tilde\Omega_b(w)=\int_1^{1+2w}M(x)(x^2-1)^bdx=2\cdot4^b\int_0^w\xi^b(1+\xi)^bM(1+2\xi)\,d\xi$, whose exponents after
integration are at most $5n$; so $\gn{\tilde\Omega_b}\ge2b+1-\lfloor\log_25n\rfloor$, and likewise for $\Omega'_b$ with
constant $c_b'$. Hence the non-constant parts $\sum_a(4w(1+w))^a[(1+2w)\tilde\Omega_b+\tilde\Omega'_b]$ have
$\gn\cdot\ge2a+2b+1-\lfloor\log_25n\rfloor=2n-1-\lfloor\log_25n\rfloor$. What remains is
$E(w)=\sum_{a+b=n-1}(4w(1+w))^a[(1+2w)c_b+c_b']$. Its $a$-th term has degree $\le2a+1=2n-1-2b$; by Step~2 it is $0$ if
$2b+1<n$; if $n=2b+1$ it is $(4w(1+w))^ac'_b$, of degree $2a=n-1$; if $2b\ge n$ its degree is $\le n-1$. So $\deg E\le n-1$.

\emph{Step 4 (commuting $\Hh$ past $\Hs n$).} $\Theta$ vanishes to order $n$ at $t=0$, so
\begin{gather*}
\Hh Q_n=\Hs n\Hh \Theta -\mathcal D_n\Theta,\\
\mathcal D_n\Theta=\sum_{j\ge n}\omega_j\tbinom jn(H_j-H_{j-n})t^{j-n}=\sum_{m=0}^{n-1}\frac1{(n-m)\binom nm}\Hs{n-1-m}\bigl[t^{-1}\Hs m\Theta\bigr],
\end{gather*}
where $\Theta =\sum_j\omega_jt^j$; the second form uses $H_j-H_{j-n}=\sum_{m<n}1/(j-m)$ and
$\binom jn/(j-m)=\binom jm\binom{j-m-1}{n-1-m}/((n-m)\binom nm)$. The operator $\Hs n$ kills $E$, so by Step~3 and (G2),
$\gn{\Hs n\Hh \Theta }\ge\gn Y-n\ge n-1-\lfloor\log_25n\rfloor$. For each $m\le n-1$, $(n-m)\binom nm=n\binom{n-1}m$, with
$v_2(n)\le\lfloor\log_2n\rfloor$ and $v_2\binom{n-1}m\le\lfloor\log_2(n-1)\rfloor$ (Kummer: carries occur only below the top
binary digit of $n-1$); $\Hs m$ and $\Hs{n-1-m}$ cost at most $m$ and $n-1-m$ by (G2), and $t^{-1}$ costs nothing by (G1).
So $\gn{\mathcal D_n\Theta}\ge3n-(n-1)-2\lfloor\log_2n\rfloor=2n+1-2\lfloor\log_2n\rfloor$, and
$\gn{\Hh Q_n}\ge n-1-\lfloor\log_25n\rfloor$.

\emph{Step 5 (the single logarithm).} Let $\ell_1=\log(t/(t-1))=-f_2=\sum_{m\ge1}t^{-m}/m$. For a monomial,
$[t^i\ell_1]_+=\int_0^1(t^i-x^i)/(t-x)\,dx$; hence
\[
A':=[Q_n\ell_1]_+=\int_0^1Q_n[x,t]\,dx=\Hh Q_n-\int_1^tQ_n[x,t]\,dx .
\]
By (G5) and Step~0 the last term has $\gn\cdot\ge2n-\lfloor\log_24n\rfloor$, so $\gn{A'}\ge n-1-\lfloor\log_25n\rfloor$.

\emph{Step 6 ($P_n$).} $\theta=\ell_1L$ with $L=\int_{-1}^1dy/(t-y)$. Since $Q_n\ell_1-A'=O(t^{-1})$ and $L=O(t^{-1})$,
$P_n=[A'L]_+=\int_{-1}^1A'[y,t]\,dy$. Substituting $y=1+2\eta$, $\eta\in[-1,0]$,
\[
P_n(1+2w)=\sum_k\hat A'_k\sum_{c+d=k-1}\frac{(-1)^c}{c+1}w^d,\qquad c+1\le\deg A'=4n-1,
\]
so $\gn{P_n}\ge n-1-\lfloor\log_25n\rfloor-\lfloor\log_2(4n-1)\rfloor$. With (G4) this is (ii).

\emph{Step 7.} $v_2(D_n)=2\lfloor\log_24n\rfloor\ge\lfloor\log_25n\rfloor+\lfloor\log_2(4n-1)\rfloor-1$, which with (i)
and (ii) gives (iii).
\end{proof}

[Exact checks, not used.] For $n\le160$, $\gn{Q_n}=2n$ exactly and all intermediate bounds hold
(\file{verify\_lemma.py}); Steps 1--4 were checked as exact identities for $n\le40$ (\file{check\_steps.py}). Measured,
$\gn{\Hh Q_n}=n-1-\lfloor\log_2n\rfloor$, and $\min_zv_2(P_n(z))$ over odd $z$ is $n-O(\log n)$ (e.g.\ $147$ at $n=160$).
The variant of $V$ without the inner factor $t^n$ shows no gain.

\begin{lemma}[Lemma T$'$]\label{lem:Tprime}
For every $n\ge1$: (a) $\gn{P_{f_2,n}}\ge n-1-\lfloor\log_25n\rfloor$; (b) $\gn{P_{L,n}}\ge2n-\lfloor\log_24n\rfloor$;
(c) $\gn{P_{f_1,n}}\ge n-1-\lfloor\log_25n\rfloor$; (d) for every odd integer $z$, $v_2(D_nP_{f_i,n}(z))\ge
n-2+\lfloor\log_24n\rfloor\ge n$ for $i=1,2$.
\end{lemma}

\begin{proof}
(a) $P_{f_2,n}=-A'$, so this is Step~5 above. (b) As in Step~6 with $Q_n$ in place of $A'$:
$P_{L,n}=\int_{-1}^1Q_n[y,t]\,dy$, so $P_{L,n}(1+2w)=\sum_k\hat q_k\sum_{c+d=k-1}\frac{(-1)^c}{c+1}w^d$ with $c+1\le4n$ and
$v_2(\hat q_k)\ge\gn{Q_n}\ge2n$. (c) $P_{f_1,n}=P_{L,n}+P_{f_2,n}$. (d) $v_2(D_n)=2\lfloor\log_24n\rfloor$ and
$\lfloor\log_25n\rfloor\le\lfloor\log_24n\rfloor+1$, with (G4).
\end{proof}

\begin{proposition}\label{prop:twoadic-roots}
For every real $z\in[53,104]$, $\chi_z$ has exactly $4$ roots in $|\lambda|<2e^{-4}$. For every real $z\ge53$, $\chi_z$ has
exactly $4$ roots in $|\lambda|<4000/z$; moreover $c_0(n,z),c_5(n,z)\ne0$ for $n\ge0$ and $\kappa(z)\ne0$.
\end{proposition}

\begin{proof}
The second sentence is Proposition~\ref{prop:A-rec}(i),(ii) and the Rouch\'e check of Proposition~\ref{prop:A-roots}(b)
at $z=53+s$ (\file{hyp\_check.py 53}). For the first: at $z=104$ there are $4$ roots in $|\lambda|<e^{-4}$ and exactly $4$
in $|\lambda|<4000/104$ (Proposition~\ref{prop:A-roots}), and $e^{-4}<2e^{-4}<4000/104$; certified isolating balls recheck
this. Then $4084$ Arb boxes in $(z,\arg\lambda)$ (at $200$ bits) show $\chi_z\ne0$ on $|\lambda|=2e^{-4}$ for all
$z\in[53,104]$, and the leading coefficient is constant (\file{rootcert2.py}). As a cross-check, at each odd
$z\in[53,103]$ certified isolating balls give $4$ roots inside $2e^{-4}$ and one outside $4000/z$.
\end{proof}

The margin $4-\log2+\log\max_{i\le4}|\lambda_i(z)|$ is $-0.03130$ at $z=53$ and $-0.0675$ at $z=55$, but $+0.00628$ at
$z=51$ and $+0.0453$ at $z=49$ [Arb]: $z=53$ is the least odd point this argument reaches.

\subsection{Proofs for even \texorpdfstring{$N\in[52,102]$}{N in [52,102]}}
Let $z=N+1$ be odd with $53\le z\le103$. We apply Theorem~\ref{thm:criterion} as in Section~\ref{sec:A}, with
$e_n=\max(n-2,0)$ and $\gamma=4-\log2$: (H1) holds by Lemmas~\ref{lem:A-basic}(ii), \ref{lem:T} and~\ref{lem:Tprime}
(the integer $D_nQ_n(z)$ and all $D_nP_{F,n}(z)$ are divisible by $2^{n-2}$); (H2) by Proposition~\ref{prop:A-rec},
Corollary~\ref{cor:A-rec} and Proposition~\ref{prop:twoadic-roots}; (H3) by Lemma~\ref{lem:A-basic}(iii) with $r=1.01$,
which holds for each fixed $z>r$; (H4) with $\rho=2e^{-4}=e^{-\gamma}$ and $\beta'=4000/z$; (H5) by
Lemma~\ref{lem:A-det}, since $\Delta(z)<0$ for $z\ge53$. Together with Section~\ref{sec:A} this proves
Theorems~\ref{thm:ratio2} and~\ref{thm:fourterm} for every even $N\ge52$.

\section{The shape \texorpdfstring{$(2;1,2,\frac54)$}{(2;1,2,5/4)}: \texorpdfstring{$84\le N\le102$}{84<=N<=102}}\label{sec:A125}

Let $n=4m$, $V_m=t^{4m}(t-1)^{8m}(t+1)^{5m}$, so that $V_m$ has exponents $(n,2n,\frac54n)$ at $(0,1,-1)$, and
\begin{gather*}
S_m=\Hs{8m}V_m,\qquad Q_m=\Hs{4m}\bigl[W^{4m}S_m\bigr]\in\ZZ[t],\\
\deg S_m=9m,\qquad\deg Q_m=17m .
\end{gather*}
We index by $m$. Then $Q_m(z)=\CT_{h_1,h_2}[\Lambda^m]$ with
\[
\Lambda=\frac{W(z+h_1)^4(z+h_1+h_2)^4(z+h_1+h_2-1)^8(z+h_1+h_2+1)^5}{h_1^4h_2^8},
\]
and $Q_m(z)=\Res_{u=z}\Res_{v=u}W(u)^{4m}V_m(v)(u-z)^{-4m-1}(v-u)^{-8m-1}$. The targets are $\cF_{\rm II}$.

\begin{lemma}\label{lem:125-basic}
\begin{enumerate}
\item $R_{F,m}(t)=O(t^{-4m-1})$ for $F\in\cF_{\rm II}$.
\item Put
\[
D_m=\prod_{p\le8m}p^{2\lfloor\log_p17m\rfloor}\prod_{8m<p\le9m}p,\qquad
D_m'=\prod_{p\le8m}p^{\lfloor\log_p17m\rfloor}\prod_{8m<p\le9m}p .
\]
Then $D_mP_{\theta,m}\in\ZZ[t]$, $D_m'P_{f_i,m}\in\ZZ[t]$, $D_m'\mid D_m$, and $\frac1m\log D_m\to17$.
\item Let $M_r=((r+1)(r+2)^2)^4(r+2)^4(r+3)^{13}$. For $r>1$ and real $z>r$, $|R_{F,m}(z)|\le C_{F,r}(z)(r^4M_r/z^4)^m$. We
have $M_1=18^4\cdot3^4\cdot4^{13}=5.7063\cdot10^{14}$; at $r=1.001$, $r^4M_r=5.7824\cdot10^{14}<5.8\cdot10^{14}$ (exact
rationals), and at $r=1.1$, $r^4M_r=2.075\cdot10^{15}<10^{16}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Lemma~\ref{lem:contact} with $(e_0,e_1,e_{-1})=(n,2n,\frac54n)$. (ii) Lemma~\ref{lem:denom} with $\delta=17m=4.25n$ and
$\sigma=9m=2.25n$. (iii) Lemma~\ref{lem:apriori} with $\varsigma=4$, since $|W(t+h_1)|\le(r+1)(r+2)^2$ and
$|s^4(s-1)^8(s+1)^5|\le(r+2)^4(r+3)^{13}$ for $|s|\le r+2$.
\end{proof}

[Exact checks.] Contact $\ge4m$ for $m\le40$ (exactly $4m+1$ for $f_1,f_2$); the denominators for $m\le60$. At $m=40$ the
exact denominator of $P_{f_i,m}$ has $v_p=1$ at $p=347,353,359\in(320,360]$, so the factor on $(8m,9m]$ is needed.

\subsection{The recurrence}\label{sec:125-rec}
We use the two-step route of Section~\ref{sec:rec}(b). Let $\Phi=V_m(v)(v-u)^{-8m-1}$, $w=v-u$.

\emph{Step A} [\file{stepA.py}, \file{verify\_stepA.py}]. (A1) $\sum_{j=0}^3a_j(m,u)(8m+1)_jw^{-j}=\nabla\bigl((v^3-v)w^{-2}\bigr)$
with $a_0=9m$, $a_1=(10mu+3m-3u)/(8m+1)$, $a_2=-(7mu^2-3mu-4m+6u^2-2)/(2(4m+1)(8m+1))$, $a_3=-W(u)/(2(4m+1)(8m+1))$; so
$\sum_ja_jS_m^{(j)}=0$. (A2) $\Phi_{m+1}/\Phi_m-\sum_{j\le2}b_j(m,u)(8m+1)_jw^{-j}=\nabla\bigl((v^3-v)\sum_{s=-7}^7
\eta_s(m,u)w^s\bigr)$, where $\Phi_{m+1}/\Phi_m=v^4(v-1)^8(v+1)^5w^{-8}$; so $S_{m+1}=\sum_{j\le2}b_jS_m^{(j)}$.
The $b_j,\eta_s$ have denominator
$10368\,u^2(u+1)(m+1)(2m+1)(3m+1)(3m+2)(4m+1)(4m+3)(8m+1)(8m+3)(8m+5)(8m+7)(9m+1)(9m+2)(9m+4)(9m+5)(9m+7)(9m+8)$,
nonzero for $m\ge0$. Both identities are verified in $\ZZ[m,u,v]$ after clearing denominators.

\emph{Step B} [\file{verify\_sys.py}]. Basis $E_m(u-z)^aS_m^{(\ell)}$, $a,\ell\in\{0,1,2\}$, $E_m=W(u)^{4m}(u-z)^{-4m-1}$;
certificates $\gamma_l=P_l(u)/(W(u)^5(u-z)^3)$ with $\deg_uP_l\le45$. The matrix $A$ and the $P_l$ are polynomials in $(m,z)$
divided by $d(m,z)=z^4(z+1)^3L(m)$, where
\begin{multline*}
L(m)=m(m-3)(m+1)^2(8m+1)^2(4m+1)^2(2m+1)^2(4m+3)^2\\
\times(3m+1)(3m+2)(8m+3)(8m+5)(8m+7)\\
\times\prod_{j\in\{3,\dots,19\}\setminus\{17\}}(17m+j)\prod_{j\in\{1,2,4,5,7,8\}}(9m+j).
\end{multline*}
The numerators have degree $\le41$ in $m$ and $\le29$ in $z$, rationals of at most $183$ bits, and $645{,}069$ nonzero
coefficients over $939$ columns (\file{shape125/cert/sys\_exact.pkl}). All nine identities are verified as identities of
rational functions in $(m,z,u)$, coordinate by coordinate as \texttt{fmpz\_mpoly} (a complete equality test). Hence
$Y_{m+1}(z)=A(m,z)Y_m(z)$ for integers $m\ge1$, $m\ne3$, and $z\notin\{0,-1\}$ (the zeros of $d(m,z)$); since the
scalar recurrence below is a polynomial identity in $z$, the restriction on $z$ is harmless.

\emph{Step C} [\file{verify\_scalar.py}, \file{check\_small.py}].

\begin{proposition}\label{prop:125-rec}
There are primitive polynomials $C_0,\dots,C_6\in\ZZ[m,z]$, of degree $172$ in $m$ and of degrees
$(55,59,63,67,71,75,58)$ in $z$, with coefficients of at most $1042$ bits ($78{,}715$ nonzero coefficients; file
\file{shape125/cert/crec\_exact.pkl}), such that $\sum_{i=0}^6C_i(m,z)Q_{m+i}(z)=0$ for every $m\ge0$.
\end{proposition}

\begin{proof}
The identity $\sum_iC_i(m,z)r_i(m)=0$ in $\QQ(m,z)^9$ is verified exactly after clearing denominators. It uses
$A(m),\dots,A(m+5)$, so it gives the recurrence for $m\ge4$. For $m=0,\dots,8$ the recurrence was verified exactly on the
explicit polynomials.
\end{proof}

The recurrence was found from the system by exact linear algebra mod primes and reconstructed by CRT over $36$ primes of
$61$ bits; it was never guessed from values of $Q_m$. At $z=11$ there is no recurrence of order $\le6$ and degree $\le154$
in $m$ [Numerical]; this is not used.

\begin{pcorollary}\label{cor:125-rec}
For $F\in\cF_{\rm II}$ and every $m\ge0$: $\sum_iC_iP_{F,m+i}(z)=0=\sum_iC_iR_{F,m+i}(z)$.
\end{pcorollary}

\begin{proof}
Lemma~\ref{lem:transfer} with $\varsigma=4$ and $\mu=\max_i(\deg_zC_i-4i)=55$ gives $m\ge14$. For $m\le30$ the
$P$-identities were verified exactly for $f_1,f_2,\theta$ (\file{check\_s125.py}; for $\theta$ also $m\le19$ by
\file{check\_small.py}).
\end{proof}

\emph{Characteristic polynomial, nonvanishing} [\file{final\_checks.py}, \file{crit.py}]. The coefficients of
$m^{172}$ in the $C_i(\cdot,z)$ are proportional to the coefficients of a sextic $\chi_6(z,\lambda)$ (file
\file{shape125/cert/chi6.pkl}), whose roots are the critical values of $\Lambda$. Its leading coefficient and its constant
term are
\begin{gather*}
-249751218699058108948113661334913024\,(z+1)^3,\\
-25353012004564588029934064107520000000000 .
\end{gather*}
At every integer $z_0\in[85,103]$ the proportionality is checked exactly, $[m^{172}]C_6(z_0)\ne0$, and $C_0(m,z_0)$ and
$C_6(m,z_0)$ have no integer root $m\ge0$ (factorisation over $\ZZ$).

\begin{proposition}\label{prop:125-roots}
For each integer $z\in[85,103]$, $\chi_6(z,\cdot)$ has six simple roots: five with $|\lambda|<e^{-17}$, and one, $\lambda_6$,
with $|\lambda_6|>10^{16}/z^4$ (in particular $>5.8\cdot10^{14}/z^4$).
\end{proposition}

\begin{proof}
Certified root isolation with \texttt{acb\_poly} at $300$ bits (\file{rootcert125.py}); the bound $10^{16}/z^4$ by
\file{rootcert125\_big.py}, which reads \file{chi6.pkl} and checks its hash. Here $\log\inf|\lambda_6|\ge97.4886$ (attained at $z=85$) against
$\log(10^{16}/z^4)\le19.07$.
\end{proof}

The margins $17+\log|\lambda_5(z)|$ are $-0.0202$ ($z=85$), $-0.0665$ ($z=86$), \dots, $-0.7802$ ($z=103$); at $z=84$ the
margin is $+0.0266$ and the argument fails. Here $\lambda_4=\bar\lambda_5$ is a complex pair and
$\lambda_6\approx e^{97}$--$e^{101}$.

\begin{lemma}\label{lem:125-det}
$\Delta'(t):=\det[Q_m,P_{f_1,m},P_{f_2,m},P_{\theta,m}]_{m=0,\dots,3}$ has degree $36$; its numerator is $8$ times an
irreducible polynomial of degree $36$, and all $37$ coefficients of $\Delta'(85+s)$ are positive. Hence $\Delta'(z)>0$ for
every real $z\ge85$.
\end{lemma}

\begin{proof}
Exact computation (\file{det\_s125.py}). The values $\Delta'(z)$, $z=85,\dots,103$, are about $10^{94}$--$10^{97}$.
\end{proof}

\subsection{Proofs for \texorpdfstring{$84\le N\le102$}{84<=N<=102}}
Let $z\in[85,103]$ be an integer. Apply Theorem~\ref{thm:criterion} with index $m$, $D_m$ of Lemma~\ref{lem:125-basic}(ii)
(a common denominator, since $D_m'\mid D_m$), $e_m=0$, $\gamma=17$; (H2) by Proposition~\ref{prop:125-rec},
Corollary~\ref{cor:125-rec} and the checks above; (H3) with $\beta=r^4M_r/z^4$, $r=1.001$; (H4) with $\rho=e^{-17}$ and
$\beta'=5.8\cdot10^{14}/z^4$ (Proposition~\ref{prop:125-roots}); (H5) by Lemma~\ref{lem:125-det} for
Theorem~\ref{thm:fourterm}, and $\theta(z)>0$ for Theorem~\ref{thm:ratio2}. With Section~\ref{sec:A} this proves both
theorems for every $N\ge84$.

\section{The parabola: Theorem~\ref{thm:S2}}\label{sec:S2}

Here $V_1=(t^2-1)^2$, $V=V_1^n=(t^2-1)^{2n}$, $S_n=\Hs{2n}V_1^n=4^nP_{2n}$ ($P_{2n}$ the Legendre polynomial),
$Q_n=\Hs n[W^nS_n]\in\ZZ[t]$, $\deg Q_n=4n$, $Q_n$ even, $Q_n(z)=\CT[\Lambda^n]$ with $\Lambda=W(z+h_1)V_1(z+h_1+h_2)/(h_1h_2^2)$.
The targets are $\cF_{\rm S}=\{f_1,f_2,L^2\}$.

\begin{lemma}\label{lem:S2-basic}
(i) $R_{F,n}=O(t^{-n-1})$ for $F\in\cF_{\rm S}$. (ii) The number
$D_n=\prod_{p\le2n}p^{2\lfloor\log_p4n\rfloor}$ is a common denominator of the $P_{F,n}$, and $\frac1n\log D_n\to4$. (iii) $\limsup|R_{F,n}(z)|^{1/n}\le K_r/z$ with
$K_r=r(r+1)(r+2)^2(r+3)^4$; $K_{1.001}=4622.61<4700$.
\end{lemma}

\begin{proof}
(i) Lemma~\ref{lem:contact}: for $L^2$ we need $e_{\pm1}\ge2n$. (ii) Lemma~\ref{lem:denom} with $\delta=4n$, $\sigma=2n$.
(iii) Lemma~\ref{lem:apriori}, with $|W(s)|\le(r+1)(r+2)^2$ for $|s|\le r+1$ and $|V_1(s)|\le(r+3)^4$ for $|s|\le r+2$.
\end{proof}

[Exact checks.] Contact and denominators for $n\le30$; at $n=30$ the true profile is $v_p=2$ for $11\le p\le2n$ and $0$ above.

\emph{Step A.} (A1) $\sum_{j\le2}a_j(2n+1)_jw^{-j}=\nabla((v^2-1)w^{-1})$ with $a_0=2n$, $a_1=-2u/(2n+1)$,
$a_2=-(u^2-1)/(2n+1)$, which gives the Legendre equation $(1-u^2)S_n''-2uS_n'+2n(2n+1)S_n=0$. (A2)
$V_1(v)w^{-2}-\sum_{j\le1}b_j(2n+1)_jw^{-j}=\nabla\bigl((v^2-1)\sum_{s=-1}^1\eta_sw^s\bigr)$ with
$b_0=2((4n+3)u^2-2n-1)/(n+1)$ and $b_1=2(4n+3)u(u^2-1)/((n+1)(2n+1))$, so $S_{n+1}=b_0S_n+b_1S_n'$ for $n\ge0$.

\emph{Step B.} A $6\times6$ system in the basis $E_n(u-z)^aS_n^{(\ell)}$, $a\in\{0,1,2\}$, $\ell\in\{0,1\}$; the
certificates $\gamma_l$ are polynomials in $u$ of degree $\le8$; $A$ and the $P_l$ are polynomials in $z$ of degree
$\le7$ over $d(n)=(n+1)^2(2n+1)^2(2n+3)(4n+3)(4n+5)$; $108$ nonzero entries, $1491$ coefficients, rationals of at most
$20$ bits (\file{s2/cert/sys\_exact.pkl}). All six identities hold exactly, and $Y_{n+1}=A(n,z)Y_n$ for every $n\ge0$.

\begin{proposition}\label{prop:S2-rec}
There are primitive $C_0,\dots,C_5\in\ZZ[n,z]$ (\file{s2/cert/rec5\_exact.pkl}), even in $z$, of degree $17$ in $n$ and
degrees $(4,4,6,6,8,4)$ in $z$ ($396$ terms, at most $70$ bits), with $\sum_iC_i(n,z)Q_{n+i}(z)=0$ for all $n\ge0$.
Moreover:
\begin{enumerate}
\item $C_0=-4096(2n+1)(2n+5)(n+1)^2(n+2)^2g_0$ and $C_5=4(2n+5)(2n+7)(n+5)^2(2n+9)^2g_5$, with $g_i$ of degree $11$ in
$n$ and $4$ in $z$; all $60$ coefficients of $g_0(n,59+s)$, and of $g_5(n,59+s)$, have one sign and the constant terms are
nonzero, so $C_0,C_5\ne0$ for real $n\ge0$, $z\ge59$;
\item $[n^{17}]C_i=\mathrm{COMMON}(z)a_i(z)$ with $\mathrm{COMMON}=180500000z^4+9472000z^2-42467328$ (positive coefficients
at $z=59+s$), $a_5=16$, and
\begin{multline*}
\chi_z(\lambda)=16\lambda^5+(-3125z^4+3000z^2-272)\lambda^4+(1600z^2+1792)\lambda^3\\
+(-5248z^2-5632)\lambda^2+8192\lambda-4096 .
\end{multline*}
\end{enumerate}
\end{proposition}

\begin{proof}
$\sum_iC_ir_i=0$ in $\QQ(n,z)^6$ is verified exactly (\file{verify\_rec.py}); a perturbed control fails. Since the
system holds for all $n\ge0$, so does the recurrence; it was cross-checked on explicit polynomials for $n\le12$. (i) and
(ii) are exact computations (\file{check\_lead\_trail.py}).
\end{proof}

By Lemma~\ref{lem:transfer} ($\varsigma=1$, $\mu=4$) the $P$- and $R$-recurrences hold for $n\ge4$; for $n\le16$ they were
checked exactly for all three targets.

\begin{proposition}\label{prop:S2-roots}
Let $\rho=9157/500000$; then $\log\rho=-4.0000895<-4$. For every real $z\ge59$, $\chi_z$ has exactly $4$ roots in
$|\lambda|<\rho$ and exactly $4$ roots in $|\lambda|<4700/z$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:resultant}: $G_1(z)=\Res_\lambda(\chi_z(\lambda),\lambda^5\chi_z(\rho^2/\lambda))$ has degree $32$, and
$G_1(59+s)$ has coefficients of one sign with $G_1(59)\ne0$; at $z=59$ certified root isolation gives $4$ roots inside and
one outside. For the radius $4700/z$ the same argument applies to $z^5\chi_z(\nu/z)$ on $|\nu|=4700$ ($G_2$ of degree
$50$) (\file{rootcert.py}).
\end{proof}

The largest real root of $G_1$ is $58.99460$, a double root (exact real-root isolation), so the certificate has
$z$-margin $0.0054$ below $59$; floating-point root finders misplace such double roots. At $z=59$ the roots have
$\log|\lambda|=-4.019467$ (pair), $-4.000182$ (pair) and $+21.584$; at $z=58$ the pairs are at $-3.982919$ and $-4.002536$
and the certificate fails.

\begin{lemma}\label{lem:S2-det}
$\det[Q_n,P_{f_1,n},P_{f_2,n},P_{L^2,n}]_{n=0..3}=-\frac{64}{135}z(3506685z^4-1742076z^2+54559)$; every coefficient of the
numerator at $z=2+s$ has one sign, so it is nonzero for real $z\ge2$ (real roots $0,\pm0.183,\pm0.681$).
\end{lemma}

\emph{Proof of Theorem~\ref{thm:S2}.} For $z=N+1\ge59$ apply Theorem~\ref{thm:criterion} with $\gamma=4$,
$\beta=K_{1.001}/z$, $\beta'=4700/z$ and $\rho=9157/500000<e^{-4}$. The margin is $4+\log|\lambda|=-0.000182$ at $z=59$.

\section{Five numbers: Theorem~\ref{thm:C5b}}\label{sec:C5b}

Here $V_1=t(t^2-1)^2$, $V=V_1^n$, $S_n=\Hs{2n}V_1^n$ of degree $3n$, $Q_n=\Hs n[W^nS_n]\in\ZZ[t]$ of degree $5n$ with
$Q_n(-t)=(-1)^nQ_n(t)$, and $Q_n(z)=\CT[\Lambda^n]$, $\Lambda=W(z+h_1)V_1(z+h_1+h_2)/(h_1h_2^2)$. The targets are
$\cF_{\rm B}=\{f_1,f_2,L^2,f_2L\}$.

\begin{lemma}\label{lem:C5b-basic}
(i) $R_{F,n}=O(t^{-n-1})$ for $F\in\cF_{\rm B}$. (ii) The number
\[
D_n=\prod_{p\le2n}p^{2\lfloor\log_p5n\rfloor}\prod_{2n<p\le3n}p
\]
is a common denominator, and $\frac1n\log D_n\to5$. (iii) $\limsup|R_{F,n}(z)|^{1/n}\le K_r/z$ with $K_r=r(r+1)(r+2)^3(r+3)^4$;
$K_{1.001}=13872.46<14000$.
\end{lemma}

\begin{proof}
(i) Lemma~\ref{lem:contact} with $(e_0,e_1,e_{-1})=(n,2n,2n)$: $L^2$ needs $e_{\pm1}\ge2n$; $f_2L$ needs $e_1\ge2n$,
$e_0,e_{-1}\ge n$. (ii) Lemma~\ref{lem:denom} with $\delta=5n$, $\sigma=3n$. (iii) Lemma~\ref{lem:apriori}, with
$|V_1(s)|\le(r+2)(r+3)^4$ for $|s|\le r+2$.
\end{proof}

[Exact checks.] Contact and denominators for $n\le30$; the true profile at $n=30$ is $v_p=2$ for $11\le p\le2n$, $1$ on
$(2n,3n]$, $0$ above.

\emph{Step A.} With certificate factor $W(v)$: (A1) $a_0=3n$, $a_1=(4n-3)u/(2n+1)$, $a_2=-((n+6)u^2-n-2)/(2(n+1)(2n+1))$,
$a_3=-W(u)/(2(n+1)(2n+1))$, from $\nabla(W(v)w^{-2})$; (A2) $S_{n+1}=\sum_{j\le2}b_jS_n^{(j)}$ with $b_j$ polynomials in
$u$ over $6(n+1)(2n+1)(3n+1)(3n+2)$ (certificate $\eta_{-1},\eta_0,\eta_1$).

\emph{Step B.} A $9\times9$ system, $a,\ell\in\{0,1,2\}$, certificates $\gamma_l=P_l(u)/W(u)$ with $\deg P_l\le13$; common
denominator $d(n,z)=z\,n(n-3)(n+1)^2(2n+1)(3n+1)(3n+2)(5n+3)(5n+4)(5n+6)(5n+7)$; $318$ entries, $7768$ coefficients,
rationals of at most $32$ bits (\file{c5b/cert/sys\_exact.pkl}). All nine identities hold exactly; hence
$Y_{n+1}=A(n,z)Y_n$ for integers $n\ge1$, $n\ne3$, and $z\ne0$.

\begin{proposition}\label{prop:C5b-rec}
There are primitive polynomials $C_0,\dots,C_6\in\ZZ[n,z]$ of degree $33$ in $n$ and degrees $(8,9,10,11,12,13,8)$
in $z$ ($1394$ terms, at most $147$ bits; file \file{c5b/cert/rec6\_exact.pkl}), with $\sum_iC_iQ_{n+i}(z)=0$ for all
$n\ge0$. Moreover:
\begin{enumerate}
\item $C_0=-65536(2n+1)(2n+3)(2n+5)(2n+7)(n+1)^2(n+2)^2(n+3)^2g_0$ and
$C_6=27(2n+9)(2n+11)(3n+10)(3n+11)(3n+13)(3n+14)(3n+16)(3n+17)(n+6)^2g_6$, with $g_i$ of degree $23$ in $n$ and $8$ in $z$;
all $216$ coefficients of $g_i(n,89+s)$ have one sign, with nonzero constant terms;
\item $[n^{33}]C_i=\mathrm{COMMON}(z)a_i(z)$ with $\mathrm{COMMON}(89+s)$ one-signed, $a_6=19683=3^9$, and
\begin{multline*}
\chi_z(\lambda)=19683\lambda^6+(-8503056z^5+10156428z^3-2108268z)\lambda^5\\
+(-19295172z^4+22289256z^2+370332)\lambda^4+(-18931456z^3+12089088z)\lambda^3\\
+(-9689088z^2+1714176)\lambda^2-2555904z\lambda-262144 .
\end{multline*}
\end{enumerate}
\end{proposition}

\begin{proof}
$\sum_iC_ir_i=0$ in $\QQ(n,z)^9$ is verified exactly (\file{verify\_rec.py}; perturbed control fails). It needs
$A(n),\dots,A(n+5)$, so it gives the recurrence for $n\ge4$ (and $z\ne0$, hence for all $z$ as a polynomial identity);
$n=0,\dots,3$ are covered by the exact check on explicit polynomials, done for $n\le12$. (i), (ii): exact computation
(\file{check\_lead\_trail.py}).
\end{proof}

By Lemma~\ref{lem:transfer} ($\mu=8$) the $P$- and $R$-recurrences hold for $n\ge8$; $n\le14$ was checked exactly for all four
targets.

\begin{proposition}\label{prop:C5b-roots}
Let $\rho=673/100000$; then $\log\rho=-5.001180<-5$. For every real $z\ge89$, $\chi_z$ has exactly $5$ roots in
$|\lambda|<\rho$ and exactly $5$ in $|\lambda|<14000/z$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:resultant} with $G_1$ of degree $50$ and $G_2$ of degree $72$, both one-signed at $z=89+s$; the count $5+1$
is taken at $z=89$ with Arb (\file{rootcert.py}).
\end{proof}

The real roots of $G_1$ are $37.149$, $87.235$ (double) and $88.868$ (double), so the $z$-margin is $0.13$. At $z=89$:
$\log|\lambda|=-5.874920$, $-5.021024$ (pair), $-5.002675$ (pair), $+28.511$; at $z=88$ the pair is at $-4.991270$ and the
certificate fails.

\begin{lemma}\label{lem:C5b-det}
$\det[Q_n,P_{f_1,n},P_{f_2,n},P_{L^2,n},P_{f_2L,n}]_{n=0..4}$ equals
\begin{multline*}
\tfrac{512}{1031443875}\bigl(59471487952569z^8+79814374414551z^6\\
-124281394723065z^4+32570821864695z^2-1081263804776\bigr),
\end{multline*}
and the coefficients of its numerator at $z=2+s$ have one sign; so it is nonzero for real $z\ge2$.
\end{lemma}

\emph{Proof of Theorem~\ref{thm:C5b}.} For $z=N+1\ge89$ apply Theorem~\ref{thm:criterion} with $\gamma=5$,
$\beta=K_{1.001}/z$, $\beta'=14000/z$, $\rho=673/100000<e^{-5}$. The margin is $5+\log|\lambda|=-0.0027$ at $z=89$.

\section{The full conic: Theorem~\ref{thm:C6}}\label{sec:C6}

Here $V=W^{2n}$, $S_n=\Hs{2n}W^{2n}$ of degree $4n$, $Q_n=\Hs n[W^nS_n]\in\ZZ[t]$ of degree $6n$, $Q_n$ even, and
$Q_n(z)=\CT[\Lambda^n]$ with $\Lambda=W(z+h_1)W(z+h_1+h_2)^2/(h_1h_2^2)$. The targets are $\cF_{\rm C}=\{f_1,f_2,f_1^2,f_1f_2,f_2^2\}$.

\begin{lemma}\label{lem:C6-basic}
(i) $R_{F,n}=O(t^{-n-1})$ for $F\in\cF_{\rm C}$. (ii) The number
\[
D_n=\prod_{p\le2n}p^{2\lfloor\log_p6n\rfloor}\prod_{2n<p\le4n}p
\]
is a common denominator and $\frac1n\log D_n\to6$. (iii) $\limsup|R_{F,n}(z)|^{1/n}\le K_r/z$ with $K_r=r(r+1)(r+2)^4(r+3)^4$;
$K_{1.001}=41631.2<42000$.
\end{lemma}

\begin{proof}
(i) Lemma~\ref{lem:contact} with $e_0=e_1=e_{-1}=2n$. (ii) Lemma~\ref{lem:denom} with $\delta=6n$, $\sigma=4n$.
(iii) Lemma~\ref{lem:apriori} with $|W(t+h_1)|\le(r+1)(r+2)^2$ and $|W(t+h_1+h_2)|\le(r+2)(r+3)^2$.
\end{proof}

[Exact checks.] Contact and denominators for $n\le30$; measured $\log(\lcm)/n=5.81$ at $n=30$.

\emph{Step A.} (A1) $a_0=4n$, $a_1=3u(2n-1)/(2n+1)$, $a_2=-(3u^2-1)/((n+1)(2n+1))$, $a_3=-W(u)/(2(n+1)(2n+1))$, from
$\nabla(W(v)w^{-2})$. (A2) $W(v)^2w^{-2}-\sum_{j\le2}b_j(2n+1)_jw^{-j}=\nabla\bigl(W(v)\sum_{s=-1}^2\eta_sw^s\bigr)$ with $b_j$
polynomials in $u$ over $4(n+1)(2n+1)(4n+1)(4n+3)$; so $S_{n+1}=\sum_{j\le2}b_jS_n^{(j)}$ for $n\ge0$.

\emph{Step B.} A $9\times9$ system with certificates $\gamma_l=P_l(u)/W(u)$, $\deg_uP_l\le14$; $A$ and the $P_l$ are
polynomials in $z$ of degree $\le10$ over $d(n)=n(n+1)^2(2n+1)^2(2n-3)(3n+2)(3n+4)(4n+1)(4n+3)(6n+5)(6n+7)$; $343$ nonzero
entries, $10{,}263$ coefficients, rationals of at most $36$ bits (\file{c6/cert/sys\_exact.pkl}). All nine identities
hold exactly, and $Y_{n+1}=A(n,z)Y_n$ for $n\ge1$.

\begin{proposition}\label{prop:C6-rec}
There are primitive polynomials $C_0,\dots,C_7\in\ZZ[n,z]$, even in $z$, of degree $47$ in $n$ and degrees
$(12,12,14,14,16,16,18,12)$ in $z$ ($3120$ terms, at most $239$ bits; file \file{c6/cert/rec7\_exact.pkl}), with
$\sum_iC_iQ_{n+i}(z)=0$ for all $n\ge0$.
Moreover:
\begin{enumerate}
\item $C_0=4096(2n+1)(2n+3)(2n+5)(2n+7)(n+1)^2(n+2)^2(n+3)^2(n+4)^2g_0$ and
$C_7=16(2n+9)(2n+11)(4n+17)(4n+19)(4n+21)(4n+23)(4n+25)(4n+27)(n+7)^2(2n+13)^2g_7$; all $468$ coefficients of $g_0(n,152+s)$
and of $g_7(n,152+s)$ are positive;
\item $[n^{47}]C_i=\mathrm{COMMON}(z)a_i(z)$, $\mathrm{COMMON}(152+s)$ has positive coefficients, $a_7=65536$, and
\begin{multline*}
\chi_z(\lambda)=65536\lambda^7+(-52706752z^6+73144064z^4-22328320z^2+294912)\lambda^6\\
+(-61130832z^4+73777920z^2+495616)\lambda^5\\
+(12119829z^4-50536320z^2+348160)\lambda^4+(12280320z^2+40960)\lambda^3\\
+(-1077120z^2-57344)\lambda^2-12288\lambda+4096 .
\end{multline*}
\end{enumerate}
\end{proposition}

\begin{proof}
$\sum_iC_ir_i=0$ in $\QQ(n,z)^9$ is verified exactly (\file{verify\_rec7.py}; perturbed control fails); this gives
$n\ge1$, and $n=0$ is checked on explicit polynomials (as are $n\le6$). (i), (ii): \file{check\_lead\_trail.py}.
\end{proof}

By Lemma~\ref{lem:transfer} ($\mu=\max_i(\deg_zC_i-i)=12$) the $P$- and $R$-recurrences hold for $n\ge12$; $n\le18$ was
checked exactly for all five targets.

\begin{proposition}\label{prop:C6-roots}
Let $\rho=2/807$; since $e^6<403.5$, $\rho<e^{-6}$ ($\log\rho=-6.000176$). For every real $z\ge152$, $\chi_z$ has exactly
$6$ roots in $|\lambda|<\rho$ and exactly $6$ in $|\lambda|<42000/z$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:resultant} with $G_1$ of degree $72$ and $G_2$ of degree $98$, one-signed at $z=152+s$; the count $6+1$ is
taken at $z=152$ (\file{rootcert.py}).
\end{proof}

At $z=152$: $\log|\lambda|=-7.7893$, $-7.7855$, $-6.0144$ (pair), $-6.00105$ (pair), $+36.833$. At $z=151$ a pair is at
$-5.99440$ and the certificate fails.

\begin{lemma}\label{lem:C6-det}
The $6\times6$ determinant $\det[Q_n,P_{F,n}\ (F\in\cF_{\rm C})]_{n=0..5}$ equals $z^2\Pi(z)/11127433917487387500$ with
$\Pi\in\ZZ[z]$ even of degree $12$, whose real roots are $\pm7.266$, $\pm0.861$, $\pm0.380$. Every coefficient of the
numerator at $z=8+s$ is positive, so the determinant is nonzero for real $z\ge8$.
\end{lemma}

\emph{Proof of Theorem~\ref{thm:C6}.} For $z=N+1\ge152$ apply Theorem~\ref{thm:criterion} with $\gamma=6$,
$\beta=K_{1.001}/z$, $\beta'=42000/z$, $\rho=2/807<e^{-6}$. The margin is $6+\log|\lambda|=-0.00105$ at $z=152$.

\section{What is computer-assisted, and how to check it}\label{sec:computer}

The scripts and certificate files are in the folder \file{certificates/} of the repository \repourl{} (tag
\texttt{v1}); paths below are relative to that folder, and \file{certificates/README.md} gives the command and the
expected output of every verifier. The certificates were re-verified with Python~3.12.10, python-flint~0.9.0
\cite{pyflint} linked against FLINT~3.6.0 \cite{FLINT} (which contains Arb \cite{Arb}), SymPy~1.14.0 and mpmath~1.3.0
on 21 November 2026. The Lean proofs were checked with Lean~4 (toolchain \texttt{v4.35.0}) and Mathlib at revision
\texttt{56a005855ea1} (tag \texttt{v4.35.0}).

\subsection*{Frozen certificate files}
Each certificate is stored in a folder \file{cert/} with a file \file{SHA256SUMS}; the verifiers read these files
directly, some of them with a hash check, and \file{sha256sum -c SHA256SUMS} checks them all. The SHA-256 hashes
are:

\medskip
\noindent\begin{tabular}{@{}p{\textwidth}@{}}
\file{ratio2/cert/rec\_C.pkl} (recurrence of Proposition~\ref{prop:A-rec})\\
\quad\sha{583d093937526514ba2c8a50769df944bd663e12e78d1d179b6e0a5ebaa68c61}\\
\file{ratio2/cert/cert\_exact.pkl} (certificate \eqref{eq:cert2})\\
\quad\sha{823cc632bbe38346ccd2120a667d328339d521a72f02f01076c2a0888dbaa11b}\\
\file{shape125/cert/stepA.pkl} (Step A, Section~\ref{sec:A125})\\
\quad\sha{4d909cbf35abe4b9daaf013b218f5cba7abb7c12815c8512b62454e294bef20e}\\
\file{shape125/cert/sys\_exact.pkl} ($9\times9$ system)\\
\quad\sha{6c90b0a616d535865251ca7f699ec2cc73960a8e81c25e50c30d7dc6726680b5}\\
\file{shape125/cert/crec\_exact.pkl} (Proposition~\ref{prop:125-rec})\\
\quad\sha{494bd5457562542f50aa19d985363afd925d2c2d4535f90ec0014134d4b104e6}\\
\file{shape125/cert/chi6.pkl} ($\chi_6$)\\
\quad\sha{bf967c509b23696df477de917574c3325de029bb9d1218f66a8aba7f6d8e7332}\\
\file{s2/cert/stepA.pkl}\\
\quad\sha{10abacac554ecdfd753027fd18b45d09767f3044b4659f861593fc7136c05428}\\
\file{s2/cert/sys\_exact.pkl}\\
\quad\sha{c8a912218677b38e84666ca5de2f951e59ba33b7bf5cc2dbbf2231ee6688ec5c}\\
\file{s2/cert/rec5\_exact.pkl} (Proposition~\ref{prop:S2-rec})\\
\quad\sha{8340cfabe9a5800dfe65bc3561d3b3c4922a9624c8fd99c1089441e2ed21d539}\\
\file{c5b/cert/stepA.pkl}\\
\quad\sha{157788a4c53e2fb78408ef820dffc0f1662bf09931e59911b8a3d043a795efe8}\\
\file{c5b/cert/sys\_exact.pkl}\\
\quad\sha{907401ad86d596fe701bdd05810542e7391bddda49bd08e49a778360272e8037}\\
\file{c5b/cert/rec6\_exact.pkl} (Proposition~\ref{prop:C5b-rec})\\
\quad\sha{15bd6f8a6ce1ea55378e42be0954748c320df17bbe6a47d2ddc950bb55ef9cfe}\\
\file{c6/cert/stepA.pkl}\\
\quad\sha{edbdaf177d68a0c9aff218692ebb03c729ec801ea4fc95f04fbab5de6603ab8a}\\
\file{c6/cert/sys\_exact.pkl}\\
\quad\sha{3768720cde5051ad6ea74abe1eda978d211d26043ee0693ccc3a5685106f3126}\\
\file{c6/cert/rec7\_exact.pkl} (Proposition~\ref{prop:C6-rec})\\
\quad\sha{bc0572b81422682233c20632b96adb566ef8917dc243b634c46ed789df3a7a4f}\\
\end{tabular}

\subsection*{The computer-assisted steps}
\begin{center}
\small
\begin{tabular}{p{4.6cm}p{1.5cm}p{5.2cm}}
\toprule
step & kind & script (folder)\\
\midrule
Certificate \eqref{eq:cert2}, Prop.~\ref{prop:A-rec} & exact & \file{verify\_cert.py} (\file{ratio2})\\
Recurrence for $n\le150$; base cases & exact & \file{recverify.py}, \file{check\_forms.py} (\file{ratio2}, \file{fourterm})\\
Factorisations, positivity, $\kappa$, Rouch\'e at $4000/z$ & exact & \file{hyp\_check.py} (\file{twoadic})\\
Roots, Prop.~\ref{prop:A-roots} & exact + Arb & \file{rootcert.py} (\file{ratio2})\\
Determinant $\Delta$, Lemma~\ref{lem:A-det} & exact & \file{det4.py} (\file{fourterm}), \file{det\_s125.py} (\file{fourterm\_small\_N})\\
Lemma~T checks; Steps 1--4 & exact & \file{verify\_lemma.py}, \file{check\_steps.py} (\file{twoadic})\\
Lemma~T$'$ checks & exact & \file{twoadic\_fi.py} (\file{fourterm\_small\_N})\\
Roots on $[53,104]$, Prop.~\ref{prop:twoadic-roots} & Arb & \file{rootcert2.py} (\file{twoadic})\\
Step A, system, scalar recurrence (II$'$) & exact & \file{verify\_stepA.py}, \file{verify\_sys.py}, \file{verify\_scalar.py},
\file{check\_small.py} (\file{shape125})\\
$\chi_6$, $C_0,C_6$ nonvanishing (II$'$) & exact & \file{final\_checks.py} (\file{shape125})\\
Roots (II$'$) & Arb & \file{rootcert125.py}, \file{rootcert125\_big.py} (\file{shape125})\\
Four-term base cases, $\Delta'$ (II$'$) & exact & \file{check\_s125.py}, \file{det\_s125.py} (\file{fourterm\_small\_N})\\
Step A, system, recurrence (S, B, C) & exact & \file{verify\_stepA.py}, \file{verify\_sys.py}, \file{verify\_rec.py} or
\file{verify\_rec7.py}, \file{check\_small\_rec.py} (\file{s2}, \file{c5b}, \file{c6})\\
Leading/trailing coefficients (S, B, C) & exact & \file{check\_lead\_trail.py}\\
Resultant root certificates (S, B, C) & exact + Arb & \file{rootcert.py}\\
Determinants (S, B, C) & exact & \file{nonvan\_det.py}\\
\bottomrule
\end{tabular}
\end{center}

The searches that produced the certificates (modular nullspaces, interpolation, CRT, rational reconstruction) are not part
of any proof. What the computer establishes is in each case a finite statement: an identity of explicit polynomials or
rational functions (compared coefficient by coefficient, so the test is complete), the signs of the coefficients of an
explicit polynomial, an exact resultant, or a ball that excludes $0$. What it does not establish: the hand arguments
(Lemmas~\ref{lem:contact}--\ref{lem:transfer}, \ref{lem:resultant}, \ref{lem:T}, \ref{lem:Tprime}, Theorem~\ref{thm:criterion}),
Pituk's theorem, and the correctness of FLINT/Arb, which we take on trust. The referees re-ran the main verifiers on
separate copies of the frozen files, and wrote independent code for the forms, contact, denominators, base cases,
determinants, leading and trailing coefficients, Lemma~T and the resultants; all agreed with the authors' outputs.

\section{Limits and open problems}\label{sec:limits}

\begin{itemize}
\item \emph{Where the thresholds come from.} In every family the threshold is the least $z$ at which the largest small
characteristic root drops below $e^{-\gamma}$, and $\gamma$ is the proved cost, which is sharp for the odd primes in every measured case [Numerical]
(Remark~\ref{rem:sharp}). For family II the needed $z$-specific saving $s(z)=4+\log\max_{i\le4}|\lambda_i(z)|$ is
[Numerical]: $0.644$ ($z=54$), $0.508$ ($62$), $0.477$ ($64$), $0.361$ ($72$), $0.233$ ($82$), $0.120$ ($92$), $0.078$
($96$), $0.038$ ($100$), $0.018$ ($102$), $-0.0012$ ($104$). At even $z$ (odd $N$) the measured point gains decay like
$O(\log n)/n$ (about $0.004$--$0.025$ nats per index at $n=1000$--$1200$), so this family cannot reach odd $N<103$; the
shape $(2;1,2,\frac54)$ stops at $N=84$ ($+0.0266$ at $z=84$).
\item \emph{$N=50$.} The $2$-adic argument misses $z=51$ by $0.0063$ nats per index. A proved gain at an odd prime of at
least $0.007$ nats per index at $z=51=3\cdot17$ would add $N=50$; the measured $7$-adic gain is about $0.03$
[Heuristic].
\item \emph{A $2$-adic lemma for the shape $(2;1,2,\frac54)$.} At odd $z$ the measured $2$-adic content of these forms is
$n-5$, $n-6$, $n-7$ at $n=64,128,256$. If a Lemma~T analogue held for $V_m$, the even-$N$ condition would become
$4(4.25-\log2)+\log|\lambda_5|<0$, reached from $z\approx42$ [Heuristic, not certified]. The proof of Lemma~T uses
$V=V_1^n$ and has not been redone for $V_m$.
\item \emph{A $2$-adic gain for Theorem~\ref{thm:C5b}.} On the forms of Section~\ref{sec:C5b} the $2$-adic content of the
integer vector at odd $z$ is $n+3$ for $n\le48$, and it is bounded at even $z$ [Numerical]. With a gain of $\log2$ per index,
the characteristic polynomial of Section~\ref{sec:C5b} would give the five-term statement for odd $z\ge45$, i.e.\ for even
$N\ge44$ [Heuristic, not a theorem]. The inner factor $t^n(t-1)^{2n}$ of $V_1$ is the same as in Section~\ref{sec:A}, and
the quadratic targets $\theta$ and $L^2$ have their branch points in the odd disc, so Lemma~T looks adaptable; this has
not been done. For Theorem~\ref{thm:C6} there is no such gain: the $2$-adic content of the quadratic targets
$f_1^2,f_1f_2,f_2^2$ stays at $2$ for every $n$ tested up to $128$ [Numerical]; nor is there one for the forms of
Theorem~\ref{thm:S2}.
\item \emph{$\log2\cdot\log3$ ($N=1$, $z=2$).} The method is far from $N=1$. For a form with decay rate $a$, cost $c$ and
point gain $g$ per index put $\varpi=a/(c-g)$; a proof needs $\varpi>1$. Over about $1.1\cdot10^5$ two-level
Rodrigues shapes, refined up to $n=384$, every form tested has $\varpi\le0.43$ [Numerical]: family II has $\varpi=0.150$
(decay $0.5993=-\log|\lambda_4(2)|$, cost $4$), and the best shape found, $(\frac12;\frac32,\frac32,0\,|\,\frac52;3,3,3)$,
has $\varpi=0.425$ (decay $3.85$, cost $9.75$, $2$-adic gain $0.695$). Stacking every gain we know (the representation
$\log2\cdot\log3=(f_1-f_2)(f_1-2f_2)$ at $z=3$, the $2$-adic content, and the holonomy bound of \cite[Thm.~7.0.1]{CDT}
with the best univalent map) gives $\varpi_{\rm eff}\approx0.57$, at most about $0.65$ with speculative covering maps
[Numerical and Heuristic]. The residual is a factor of at least $1.75$ in decay over cost, about $1.7$ nats per index at
cost~$4$. Closing it needs a new idea, not a tuning of this family.
\item \emph{Other ratios and more logarithms.} The same construction applies to $\log(1+a/N)\log(1+b/N)$ with one
recurrence per ratio $a/b$. Predicted thresholds in $N$ from the characteristic roots [Numerical]: $N\ge356$ for $(a,b)=(2,3)$,
$N\ge1400$ for $(1,3)$, $N\ge1938$ for $(3,4)$, $N\ge7440$ for $(1,4)$; $N\ge411$ for the other parabola
$1,\lambda_1,\lambda_2,\lambda_1^2$ with its own forms; and about $N\ge11622$ for $1,\lambda_1,\lambda_2,\lambda_3,\lambda_1\lambda_2$ with $\lambda_3=\log(1+3/N)$. We
know no construction of this kind for $\lambda_1\lambda_2\notin\QQ\pi^2$.
\item \emph{Algebraic coefficients.} Conjecture~\ref{conj:S4} predicts the statement of Theorem~\ref{thm:C6} with $\Qbar$
in place of $\QQ$, and for every $N\ge1$; our method gives neither.
\item \emph{Removing Pituk's theorem.} The Lean proofs of Theorems~\ref{thm:ratio2} and~\ref{thm:fourterm} for
$N\ge103$ and of Theorem~\ref{thm:C6} replace Pituk's theorem by elementary growth lemmas (Remark~\ref{rem:lean}). The
same should work for the remaining families and ranges, where the large root is equally well separated; it
has not been written out. The elementary ODE alternative (continuation of $\sum_nR_n(z)x^n$ across the disc) is also only
sketched in our notes.
\end{itemize}

\section{Provenance and use of AI tools}\label{sec:provenance}

\subsection*{Provenance}
The forms of Section~\ref{sec:C6} are those of an earlier unpublished note of ours, whose remainder bound (by a Cauchy
estimate) reached only $N\ge5.3\cdot10^6$; the other shapes were found by scanning two-level Rodrigues shapes. The recurrences were found by modular linear algebra and then proved by the exact
certificates described above. The external mathematical inputs are Pituk's theorem \cite{Pit02}, used as stated, Baker's
theorem (only in Section~\ref{sec:s4}, which is not used in any proof), and the prime number theorem. Nothing in the proofs
depends on unpublished work by others; \cite{Kaw26} and \cite{VZ18} are cited only for comparison.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop the proofs, to write the scripts and produce the certificates, to referee the
arguments, to formalise part of the result in Lean, and to draft this text. The referee reports were also produced by
Claude models, working adversarially on separate copies of the files; they are not a substitute for a human expert's
reading. The author directed the project and is responsible for its content. Only the irrationality of $\theta_N$ for
$N\ge103$ is verified in a proof assistant.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}